\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,etoolbox}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{tikz,booktabs,needspace}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{inkblue}{HTML}{234E62}
\definecolor{paleblue}{HTML}{EEF5F7}
\definecolor{palewarm}{HTML}{F8F3EA}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\Id}{\operatorname{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\Hi}{H_{\mathrm{in}}}
\newcommand{\Hd}{H_{\mathrm{d}}}
\newcommand{\Hr}{H_{0}}
\newcommand{\Hs}{H_*}
\newcommand{\Sref}{\Sigma_0}
\newcommand{\Sin}{\Sigma_{\mathrm{in}}}

\newcommand{\LS}{\operatorname{LS}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\title[Write and Read for a Passive 3D Quantum Memory]{Fault-Tolerant Write and Read for a Passive 3D Quantum Memory}
\author{Harjas Sandhu}
\address{The University of Queensland}
\email{harjas.sandhu@student.uq.edu.au}
\date{20 November 2026}
\hypersetup{pdftitle={Fault-Tolerant Write and Read for a Passive 3D Quantum Memory},
 pdfauthor={Harjas Sandhu},pdfsubject={Reference-safe transfer and exact coupled thermal dynamics},
 pdfkeywords={stabilizer codes, passive quantum memory, fault tolerance, thermal encoding, Gibbs preparation}}
\patchcmd{\abstract}
  {\item[\hskip\labelsep\scshape\abstractname.]}
  {\item[]\begingroup\centering\scshape\abstractname\par\endgroup
   \smallskip\noindent\ignorespaces}
  {}{\PackageError{abstract-layout}{Could not format the AMS abstract heading}{Check the abstract environment in amsart.cls.}}
\begin{document}
\raggedbottom
\begin{abstract}
We construct a write--hold--read channel for an unknown qubit initially encoded in a protected block, including its entanglement with an inaccessible reference. The powered interfaces use noisy, bounded-range operations and return a protected output block. During storage a three-dimensional stabilizer bank exchanges energy with an interacting exterior through sparse contacts. An exact local change of basis confines the exterior's action on the bank to a fixed region. A single syndrome witness controls the coherent evolution in that region and both noisy endpoints. With sufficiently sparse contacts and sufficiently small fixed endpoint noise, the logical error is stretched-exponentially small in the bank size, uniformly over all finite hold times and exterior sizes. The logical bound applies to a zero-syndrome target without thermal preparation. A separate compensated writer prepares a state warm relative to the bank's actual Gibbs state. A uniform XY chain supplies a costed example of a canonical exterior at fixed positive temperature. The model uses qualified switching, fresh reset supplies and trusted classical control.
\end{abstract}
\maketitle
\section{The write--hold--read problem}\label{sec:intro}

A client of a quantum memory should be able to hand it a protected qubit and recover a protected qubit later. The stored state can be unknown and entangled with qubits that never enter the memory. A thermal retention theorem usually begins after the handover and describes an initially encoded state. The physical handover itself leaves errors. Increasing the size of the input block does not suppress a fault in the last unprotected step of the encoder. Retrieval has a corresponding vulnerability before the data are captured into protected blocks.

We give both interfaces for a three-dimensional stabilizer bank in contact with an interacting exterior. The exterior can exchange energy with the bank. The geometry and Hamiltonian nevertheless restrict which bank degrees of freedom it can affect, for any duration. The key is that a bounded local change of basis makes the bank Hamiltonian a sum of commuting terms. A contact can couple to all of its neighboring terms in this basis, but commutativity prevents that region from growing. The remaining question is whether the actual terminal decoder corrects an arbitrary coherent error there together with both noisy interfaces. We prove this by containing all intermediate syndromes in one set of check coordinates.

\paragraph{Channel and convention.}
Write $N$ for the bank data-qubit count, $L$ for the exterior site count, and $m$ for the number of joining contacts. The bank also has $\Theta(N)$ internal spins. The input is a level-$K$ concatenated Steane block in its code encoding $\mathcal E_K$. The reader returns a physical protected block of the same kind, allowing a residual syndrome gauge. Its logical output is tested with the virtual decoder $\mathcal D_K$. For channels $\Phi,\Psi$ we use $d_\diamond(\Phi,\Psi)=\tfrac12\|\Phi-\Psi\|_\diamond$, equivalently the maximum half trace distance on arbitrary reference-entangled inputs. The device does not apply $\mathcal D_K$ as a final bare gate.

\Needspace{14\baselineskip}
\begin{theorem}[Time-uniform protected write and read]\label{thm:main}
There is a bounded-density, bounded-range three-dimensional family of banks based on the randomly embedded CSS hierarchy of Balasubramanian, Davydova and Lin (BDL), with constants $\theta,c,C>0$. Use the switched physical model of \cref{sec:physical} and the protected circuits of Appendix~\ref{sec:active}. Fix a finite positive temperature for the powered reset supply, with a fixed reset gap large enough for the fault threshold. The qualified gates, resets and meters admit sufficiently small, size-independent positive fault rates. The basic interface permits jointly local-stochastic Pauli faults at the Clifford locations and arbitrary channels on a local-stochastic set of marked rotation cells, as specified in \cref{sec:faultmodel}.

The writer targets the zero check syndrome. Hold the actual bank and exterior under their joint time-independent Hamiltonian $\Hs$ for any finite $t\geq0$. Write $\mathcal U_\uparrow,\mathcal U_\downarrow$ for the two finite switch sequences, including inner restoration and attenuation. If $m$ contacts have uniformly bounded physical supports and incidence, the decoded channel, for any fixed initial stock, is
\begin{equation}\label{eq:channel}
 \Lambda_t=
 \underbrace{\mathcal D_K\circ\mathcal R}_{\text{powered read}}
 \circ\mathcal U_\downarrow
 \circ\underbrace{\Ad(\e^{-\ii t\Hs})}_{\text{passive hold}}
 \circ\mathcal U_\uparrow
 \circ\underbrace{\mathcal W_0\circ\mathcal E_K}_{\text{powered write}} .
\end{equation}
Here stock means the retained internal spins and the exterior, including any independent canonical exterior at the chosen temperature. With $\epsilon_{\rm top}$ the sum of the powered write and read comparison exceptions, there is the bound
\begin{equation}\label{eq:headline}
 d_\diamond(\Lambda_t,\Id)\ \le\
 \epsilon_{\rm top}+ C N\exp(C_m m-cN^\theta)
 \qquad(t\ge0).
\end{equation}
The constants are independent of $N,L,m,t$. In fact, when stock $B$ is an input and is retained at output, there is a stock channel $\Xi_t$ for which the joint device is within the same bound of $\Id\otimes\Xi_t$ in half diamond distance. This includes initial correlations among the logical input, the stock and an inaccessible reference.

With $K=O(\log N)$ the powered bank operations, including their space, time and number of resets, are polynomial in $N$, and $\epsilon_{\rm top}\le C e^{-b_0N^\theta}$ for a fixed $b_0>0$. For any fixed $0<\alpha<\theta$ and $m=O(N^\alpha)$, the total error is $O(e^{-bN^\theta})$ for some $b>0$ at every finite hold time. The same conclusion holds for $m\le \kappa_0N^\theta$ with a sufficiently small constant $\kappa_0$. No correction rounds, resets or feedback take place during the hold. Exterior size and any preparation of that exterior are charged separately.
\end{theorem}

\subsection*{From physical contact to logical recovery}

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[
 stage/.style={draw=inkblue,rounded corners=3pt,text width=.246\textwidth,
 minimum height=27mm,align=center,inner sep=5pt,outer sep=0pt},
 arrow/.style={-{Latex[length=2mm]},thick,inkblue},
 node distance=5mm,font=\small]
 \node[stage,fill=palewarm] (w) {\textbf{Powered write}\\
 Protected input\\ Noisy local landing};
 \node[stage,fill=paleblue,right=of w] (h) {\textbf{Passive hold}\\
 Interacting exterior\\ Fixed bank footprint};
 \node[stage,fill=palewarm,right=of h] (r) {\textbf{Powered read}\\
 Noisy capture\\ Protected output};
 \draw[arrow] (w) -- (h);
 \draw[arrow] (h) -- (r);
 \node[below=3mm of h,font=\scriptsize,align=center] {Finite attachment and detachment ramps at the two boundaries};
\end{tikzpicture}
\caption{The full check footprint includes both noisy endpoints, the joining contacts and the commuting bank terms those contacts meet after local diagonalization. During the hold, the exterior can evolve throughout its volume. Only its bank footprint enters the decoder bound.}
\label{fig:overview}
\end{figure}

\emph{Write.} A protected Clifford circuit encodes the data in a specified check sector. The zero-syndrome target is sufficient for \cref{thm:main}. An encoded Bell splice provides a new physical block for each token before the noisy local landing. This is useful even when the original encoder is logically correct, because it can leave correlated physical syndrome gauges on its output blocks.

\emph{Hold.} Each internal resonance has a two-level exchange block. Rotating these blocks separates a commuting diagonal bank energy from the true bank--exterior interaction. In these coordinates, terms disjoint from the original contact supports factor out of the entire unitary, including both ramps. The resulting coherent error on the bank can be arbitrary within a fixed region of $O(m)$ sites. This is an exact identity, so the proof does not accumulate a per-unit-time error.

\emph{Read.} The BDL hierarchy reduces valid fine syndromes to coarser ones. A single-site Pauli acts trivially in the section's logical coordinates if the relevant reduction vanishes at the bottom. Each Pauli word supported in the contact region and the two endpoint error supports has all of its syndrome prefixes in one check envelope. Unless the envelope contains a connected history reaching the bottom, every word has the same logical action. An expansion of the actual coherent evolution in such words proves a channel identity before the exterior is discarded. The noisy capture and protected syndrome measurement realize that decoder.

\subsection*{Thermal preparation and prior results}

A second writer prepares a controlled thermal distribution despite noise in its last physical step. It inverts the calibrated \emph{joint} distribution of occupied check and spin changes, on the space of valid labels. The inverse is positive for the actual resonance Hamiltonian at sufficiently low fixed positive temperature and small endpoint error. \Cref{thm:warm} gives the canonical order bound on the physical state left by this writer. The same time-uniform mechanism works with a prepared thermal syndrome, with its warm comparison factor multiplying the failure probability. For a concrete canonical exterior we use an open XY chain with nonzero exchange and extensive heat capacity. Appendix~\ref{sec:cooling} specifies a costed, spectrally resolved preparation port.

BDL provide their code family, local syndrome reductions and the stability mechanism underlying the decoder. Their thermal theorem starts from a thermal encoding in a Gibbs-stationary local dynamical model \cite[Theorems 1.1--1.2 and 2.6, \S\S1.3 and 2.5]{bdl}. Our use of the code and the scope of the imported reductions are spelled out in Appendix~\ref{sec:history}. The original powered interface and canonical resonance construction are developed in the companion notes \cite{ports,canonical}. The time-uniform result adds a confinement and correction argument for the prescribed physical reader. It also gives a zero-syndrome preparation and allows certain correlated endpoint faults. Section~\ref{sec:scope} compares these contracts with closely related stability, thermal preparation and fault-tolerant constructions.
\section{The physical model}\label{sec:physical}

\subsection{Bank, syndrome and logical coordinates}

Let $S_a$ be the actual commuting Pauli checks of the BDL bank on the data register $D$. We keep all physical checks, including dependent ones. Set
\begin{equation}\label{eq:hb}
 H_B=J_B\sum_a \frac{I-S_a}{2},\qquad J_B>0.
\end{equation}
The set $\mathcal S$ of valid sign bits is the image of the Pauli-to-syndrome map $h$. The simultaneous syndrome projector $\Pi_\sigma$ has rank two for every $\sigma\in\mathcal S$. Fix an isometry $V$ of the zero-syndrome code and a Pauli section $D_\sigma$ with $h(D_\sigma)=\sigma$ and $D_0=I$. We use the recursive section specified in \cref{sec:history}. The isometries $V_\sigma=D_\sigma V$ identify the data Hilbert space with the logical qubit and the syndrome register. The input code isometry $\mathcal E_K$ refers instead to the client's Steane block.

For a one-qubit Pauli $P$, the change of syndrome $\sigma\mapsto\sigma+h(P)$ may have a residual logical action
\begin{equation}\label{eq:cocycle}
 V_{\sigma+h(P)}^*P V_\sigma .
\end{equation}
It is a logical Pauli up to phase. BDL's stability argument says that \eqref{eq:cocycle} is scalar for single-site flips of either CSS type whenever the corresponding reduced syndrome vanishes at the fixed bottom level. We give the terminal lookup and verify this property, together with the connected-history estimates, in \cref{sec:history}.

\subsection{Real resonance cells}

Choose a one-site $X$ or $Z$, denoted $P_i$, with at least one affected check. Let $F_i$ be those checks. On a syndrome $\sigma$ the energy change caused by $P_i$ is $d_i(\sigma)=J_B\sum_{a\in F_i}(1-2\sigma_a)$. Select its positive value $\Delta_i$ at the vacuum, and define
\begin{equation}\label{eq:gap-proj}
 \Pi_i=\sum_{\substack{z\in\{0,1\}^{F_i}\\J_B\sum_{a\in F_i}(1-2z_a)=\Delta_i}}
     \prod_{a\in F_i}\frac{I+(-1)^{z_a}S_a}{2},
 \qquad \Pi_i'=P_i\Pi_i P_i .
\end{equation}
A forbidden local pattern contributes a zero projector. Conjugating by $P_i$ reverses the gap, so $\Pi_i\Pi_i'=0$. The full support includes the support of \emph{every} check in $F_i$. Bounded weight, incidence and diameter make this a bounded-size set in a fixed-radius ball.

Select pairwise disjoint full supports. A candidate conflicts with only a bounded number of others by fixed range and bounded density, so a greedy independent set retains $\Theta(N)$ candidates. Every top data qubit of this hierarchy lies in a square, hence has an available flip. Put one spin, with number operator $n_i=\ket{1}\bra{1}_i$, adjacent to each retained support. With fixed small, real $g_i\ne0$, set
\begin{align}
 Q&=H_B+\sum_i\Delta_i n_i, &
 T_i&=P_i\Pi_i\otimes\ket{0}\bra{1}_i,\
 A_i&=g_i(T_i+T_i^*), &
 \Hi&=Q+\sum_i A_i .\label{eq:hin}
\end{align}
The positive data gap exactly cancels loss of the spin excitation, so $[Q,T_i]=0$. The initial and final projections of $T_i$ are $E_i^+=\Pi_i\otimes n_i$ and $E_i^-=\Pi_i'\otimes(I-n_i)$. On each resonant pair $T_i$ maps the first level to the second. Hence
\[
 U_i=\exp\bigl[\tfrac\pi4(T_i-T_i^*)\bigr],
 \qquad
 U_i(E_i^+-E_i^-)U_i^*=T_i+T_i^*.
\]
The unitary acts as identity on inactive levels and commutes with $Q$. Disjointness gives a depth-one physical layer $U=\prod_i U_i$, and
\begin{equation}\label{eq:diag}
 \Hi=U\Hd U^*,\qquad
 \Hd=Q+\sum_i g_i(E_i^+-E_i^-).
\end{equation}
In this basis the joint canonical law of the signs $\sigma$ and spin occupations $b$ is
\begin{equation}\label{eq:pi}
 \pi(\sigma,b)=Z^{-1}\exp[-\beta E(\sigma,b)],\qquad
 E(\sigma,b)=J_B|\sigma|+\sum_i\Delta_i b_i+\sum_i f_i(\sigma,b_i),
\end{equation}
where $f_i=g_i(\mathbf 1_{E_i^+}-\mathbf 1_{E_i^-})$ on the diagonal labels. It vanishes at $(0,0)$. The spin gaps lie in a fixed positive interval. The logical coordinate is degenerate, so at fixed $(\sigma,b)$ the canonical logical state is $I_2/2$.

A spin excitation at a selected pattern can oscillate into a data defect. Both levels have the same bare energy and split by $2|g_i|$. Their canonical weights have ratio $e^{2\beta|g_i|}$ in order of lower to higher energy. A reference that drops these terms can incur an extensive error in its log weights.

\subsection{Reservoir and switching}

Let $H_E$ act on $L$ finite-dimensional sites. The site dimension and the number, norm and range of its terms through a site are bounded uniformly in $L$. Fixed temperature refers to the prepared canonical state. The hold includes exact energy exchange and does not impose a time-independent local temperature. The joint placement of bank and exterior is in $\mathbb R^3$ at bounded density. A bank alongside a chain, or a collection of chains with disjoint docking points, satisfies this requirement. The $m$ contacts $J=\sum_{a=1}^m J_a$ are finite-range Hermitian terms with bounded support, norm and incidence. Each touches the exterior and the internal bank. An exchange between a selected internal spin and an exterior endpoint is one example. The conjugate $U^*J_aU$ adds only cells intersecting the original support, each of bounded diameter and cardinality. It therefore still has fixed bounded physical support. This accounts for the full projector support in \eqref{eq:gap-proj} even when a contact meets more than one cell.

For the canonical experiment, before attachment the exterior is supplied in $\Sigma_E=e^{-\beta H_E}/\Tr e^{-\beta H_E}$, independently of the writer and input. Put
\[
 \Sref=\Sin\otimes\Sigma_E,\quad
 \Sin=e^{-\beta\Hi}/\Tr e^{-\beta\Hi},\quad
 \Hr=\Hi+H_E,\quad \Hs=\Hr+J.
\]
Tensor identities are implicit. The ramp profiles $u_\uparrow,u_\downarrow\in[0,1]$ change from 0 to 1 and from 1 to 0 over bounded durations $\tau_\uparrow,\tau_\downarrow$. For instance, use $3z^2-2z^3$ and its reverse with normalized ramp time $z\in[0,1]$. Each evolves exactly with $\Hr+u(v)J$. Between them the Hamiltonian is exactly $\Hs$, and only this unitary acts on the held registers. Controls and reset supplies are disconnected. The logical result also permits arbitrary detachable stock, including correlations with the client, if the stock is isolated from the powered data circuits except at the specified rotations. Approximation of a prescribed canonical stock is charged in joint trace distance when that physical state is part of the requested experiment. It is unnecessary to charge such an approximation for logical recovery alone.

With $J=0$, the known local terms of $\Hi$ are inactive during Clifford operations and during $U$ and $U^*$. After the writer's last noisy operation, a finite scalar ramp restores $\Hi$. After detachment a scalar ramp turns $\Hi$ off before capture. In these two subintervals the Hamiltonian is $a(v)\Hi+H_E$ with $0\le a(v)\le1$ and the active supplies disconnected. These evolutions are diagonal in the rotated coordinates and preserve the uncoupled canonical state. Equivalently, a qualified exact counterdrive can implement the indicated inactive gate mode. These are assumptions on the actual controls and the absence of unmatched overlap. Detaching the exterior alone leaves $\Hi$ active.

\subsection{Active faults, supply and timing}\label{sec:faultmodel}

The active circuit uses finite-time bounded-range Clifford pulses, $X/Z$ meters, idles, trace-and-replace slots and bounded-cell rotations. Its padded space--time schedule includes all finite bare waits, classical latencies and conditional gates. We use the following fault contracts.

\begin{enumerate}
\item For the zero-syndrome writer and its reader, the Clifford and meter fault record is sampled independently of the quantum input and stock. For every set $T$ of primitive locations, the probability all of them are faulty is at most $p^{|T|}$. Conditional on the complete record the faults are supported Pauli offsets or classical report flips. Replacements trace out the previous carrier and bring in fresh stock. Fault paths must respect the fixed gate supports, inputs, disjoint private routes and whole-stock controls of Appendix~\ref{sec:active}.
\item A layer of $U_i$ or $U_i^*$ may have an exogenous marked set of full rotation cells. The probability a prescribed set of $u$ cells is marked is at most $p_{\rm rot}^u$. On each record the conditional rotation channel is the ideal layer with a trace-preserving error operation supported on the union of marked cells. This includes arbitrary coherent and correlated errors within the marked union, independent of any classical Pauli description. The marked sets and the Clifford faults may be statistically dependent. The channel on the marked union does not access the logical input before it reaches the cells, the reference or an uncontrolled memory coupled to the Clifford circuits. In a disjoint-cell pulse, a fault supported within a marked cell can be moved across its ideal rotation by conjugation without increasing support.
\item For the compensated writer we use the more specific independent Pauli instrument of \cref{sec:writer}. The complete-cell rotation error is depolarizing. A rate-bounded full-cell depolarizing generator during a finite qualified pulse realizes this law because it commutes with every unitary on that cell. In particular its actual noise can be moved before $U_i$ exactly. The nominal law uses the full correlated labels of a cell. For its time-uniform read estimate we use the product instrument at both endpoints, with independent read marks.
\end{enumerate}

All these hypotheses describe the actual faults during the powered portions. They do not authorize residual terms spread throughout the bank during passive storage. In particular, the inactive Hamiltonian windows used for Clifford processing and capture are qualified windows. Appendix~\ref{sec:crossover} gives another terminal window with the bare energy continuously present and with nonzero exchange.

A fresh spin prepared at a fixed positive inverse temperature $\beta$ and a finite reset gap $G$ has occupation probability $(1+e^{\beta G})^{-1}$. Given the fault threshold, one can fix $G$ so the reset error is within its allotted part of the budget. The reset gap may exceed the held gaps $\Delta_i$. Exact replacement destroys previous scratch correlations; its transfer faults are charged. The theorem uses the supply of independent reset carriers as an active resource. Finite-time relaxation of a reused spin needs a corresponding joint replacement estimate. The zero-syndrome writer needs no reset of the \emph{retained} internal spins for its logical guarantee. They are assumed idle and isolated from the client and the protected apparatus until the designated cell rotations.

Trusted finite-speed wires and latches implement classical processing, including measurement reports and synchronized release. The noise model allows faults on quantum meters and actuators. A shared controller or clock failure needs a separate model. All gates, latencies, calibration and resets before attachment and after detachment are charged. A bounded-speed command needed to begin readout may be delivered in advance or its latency included in $t$. The bank has sole custody of the client qubit during the hold.
\section{Physical release and compensated Gibbs preparation}\label{sec:writer}

Both writers use the same protected global encoder and the same local landing. In the zero-syndrome version the protected circuit implements $V$ with no syndrome offset. No target distribution is sampled, and the retained spins can start in an arbitrary state, possibly correlated with the input and exterior. The physical release generally has a nonzero syndrome from terminal faults. \emph{Zero syndrome} refers to the target, before those faults.

For the second version the goal includes the physical state left at release. The target is a distribution on joint syndrome and spin labels, chosen so the actual noisy release is warm relative to the canonical state of $\Hi$. Warmth means domination in positive operator order, up to separately charged exceptional paths. It is a statement about the joint bank of data and internal spins. It need not follow from high fidelity on the logical port.

\subsection{The terminal fault law}

The protected encoder implements the CSS encoding $V$ and the Pauli $D_\sigma$ for a sampled target $x=(\sigma,b)$. It keeps each intended data qubit in its own level-$K$ Steane block. Each data qubit is then teleported into the untouched half of a separately prepared encoded Bell pair. The measured incoming half and the measured half of this Bell pair are discarded. After correcting the Bell label, each destination block is lowered and transported to its assigned data site. The spin labels are written using independent fresh resets and padded $X$ or identity pulses. The last quantum layer applies the rotations $U_i$ on their full cells. The terminal bare delays and the rotations are in the calibrated active model.

In the independent Pauli model, after comparison to a correct protected computation and Bell splice, the pre-rotation terminal errors are Pauli marks $e_i$ with a law
\begin{equation}\label{eq:terminal-product}
 \nu(e)=\prod_i\nu_i(e_i).
\end{equation}
The cells are the complete resonance supports with their spins, plus singleton sites left over. Disjoint route and reset histories up to the common end time are used per token. Grouping all tokens of a resonance cell with its fixed-size gate noise gives \eqref{eq:terminal-product}, with arbitrary correlations within each cell. The covariant full-cell noise of each $U_i$ is moved before $U_i$ in this formula. The logical input and classical target do not change the law. Each $\nu_i$ has nonidentity mass at most $C p$, where $C$ is independent of $N$. A deliberate, small independent full-cell Pauli randomization gives a fixed positive floor for every cell outcome. It is implemented and charged as a full-support depolarizing slot. This construction also covers the correlated data and spin-label flips from its full-cell faults. Calibration of separate single-site flip rates would not determine this law.

For each error $e_i$, write $g(e_i)$ for the change in the two syndrome sectors and bath occupations induced by the Pauli. It preserves the group $\mathcal S\times\F_2^{n_B}$ of valid labels, where $n_B$ is the number of internal spins. Let $K_i$ be the average of these shift maps for a nominal calibrated law $\widehat\nu_i$, and let $K=\prod_i K_i$. The full-cell floor and small fault probability can both be retained in the nominal laws. For $\kappa>0$ we require
\begin{equation}\label{eq:calibration}
 \abs{\log\nu_i(e_i)-\log\widehat\nu_i(e_i)}\leq\kappa
\end{equation}
outside a calibration exception. The dimensionless local energy tables are known to the sampler. One can choose fixed rational parameters or supply approximations with the precision budget below. If nominal energies or temperature are used, a uniform error $\kappa_E$ in each dimensionless local energy table charges another $O(N\kappa_E)$ in log comparison. The theorem can use exactly specified energies and temperature.

\begin{theorem}[Compensated warm release]\label{thm:warm}
Fix sufficiently large finite $\beta$, small nonzero resonance couplings as in \eqref{eq:component-energy}, and the independent and calibrated terminal model just described. At sufficiently small fixed positive active noise, the writer prepares an unknown logical input in the physical bank with the following properties. Up to the compiler, calibration and sampling exceptions, the release is a common substate of an unconditional comparison release $\rho_{\rm in}$ with bank marginal $\rho_{\rm in}\le M\Sin$. For exact dimensionless energy tables one may take
\[
 M=4\exp(2B_j+C N\kappa), \qquad B_j\le C N e^{-j}.
\]
An additional $C N\kappa_E$ in $\log M$ suffices for uniform local table error $\kappa_E$. The logical state at release, tested in the canonical syndrome coordinates after $U^*$, has half diamond error at most the endpoint exceptions plus $C N M e^{-cN^\theta}$. Both statements hold for reference-entangled input. The sampler and calibrated powered writer use polynomial work for $j=O(\log N)$, inverse-polynomial calibration tolerance and $\log(1/\delta_{\rm samp})=O(N^\theta)$.
\end{theorem}

\subsection{Compensation and actual warmth}

Each $K_i$ is near identity on the finite group algebra of Pauli shifts. The inverse need not be positive on arbitrary distributions. Applied to the particular $\pi$ of \eqref{eq:pi}, it is positive if the fault rates are small enough at the chosen $\beta$. Appendix~\ref{sec:compensation} constructs
\begin{equation}\label{eq:pretarget}
 \mu=K^{-1}\pi>0,\qquad
 \mu_j\leq 2e^{2B_j}\mu,\qquad B_j\leq C N e^{-j}.
\end{equation}
Here $\mu_j$ is the positive truncated law that the writer samples, to total variation error $\delta_{\rm samp}$. A truncation $j=O(\log N)$ gives $B_j=O(N^\alpha)$. The runtime and bit precision are polynomial, including for $\delta_{\rm samp}=\exp[-\Omega(N^\theta)]$. A one-bit example is instructive. If the target occupation is $q$ and the instrument flips a bit with probability $p$, the prepared occupation must be $(q-p)/(1-2p)$. The sign restriction $p\leq q$ is real. In the full model the inverse acts on valid joint labels and its positivity is a uniform low-activity estimate.

Use the same true terminal fault marks when comparing the physical write with its protected-compiler counterpart. Bad high-level paths and a failure to couple the implemented sampler to $\mu_j$ contribute to $\epsilon_{\rm end}$. No product law is asserted after conditioning on high-level success. Under the unconditional comparison law, the coupled input $x\sim\mu_j$ and the actual marks have joint likelihood at most
\begin{equation}\label{eq:tilt}
 D_N=2\exp(2B_j+C N\kappa)
\end{equation}
relative to $x\sim\mu$ and $e\sim\prod_i\widehat\nu_i$, drawn independently. If approximate energy tables are supplied, include $C N\kappa_E$ in this factor and compare their Gibbs law pointwise to \eqref{eq:pi}. The nominal output label $y=x+g(e)$ is exactly distributed as $\pi$. The physical output of a comparison branch, in the diagonal frame, is supported in the $y$ sector, with arbitrary logical density matrix of trace one. After $U$, therefore, its averaged system marginal is bounded by
\begin{equation}\label{eq:warm-order}
 \rho_{\rm in}\leq 2D_N\Sin,qquad M=2D_N .
\end{equation}
The factor two accounts for the canonical logical density $I_2/2$. The retained system includes the physical internal spin labels. With an independently supplied canonical exterior, tensoring gives $M\Sref$ order on the joint bank and exterior marginal at attachment. The scalar inner restoration preserves it. More precisely, the actual protocol agrees on the coupled good paths with this positive comparison state. Their common substate is dominated by it, and the discarded mass is charged in the channel error. This claim makes no order comparison on the reference.

\subsection{Correct logical state at release}

We give the additional estimate that warmth alone cannot supply. Write $\supp_\sigma x$ for the set of the occupied source check coordinates of a label. The actual terminal Pauli can be factored into one-qubit $X$ and $Z$ operations, and the syndrome of every prefix lies inside
\begin{equation}\label{eq:write-envelope}
 A=\supp_\sigma y\,\cup\,
   \{\text{source checks meeting a marked error cell}\}.
\end{equation}
This includes the starting syndrome, since it is obtained from $y$ by the full shift. It also includes the intermediate syndrome after the $X$ part of a $Y$ fault. The set in braces refers to all checks incident on that full support, without cancellations. The first part of \eqref{eq:write-envelope} under the nominal comparison law has arbitrarily small setwise local-stochastic parameter by Lemma~\ref{lem:ls}. The second part also has one. To see this, for any required set of $r$ check coordinates, choose for each a marked incident cell. There are at most $d^r$ choices for a fixed incidence bound $d$, at least $r/d'$ distinct cells in each choice, and the chosen cell marks are independent with probability at most $Cp$. The bound is $(d(Cp)^{1/d'})^r$. No independence between the two parts of \eqref{eq:write-envelope} is needed. If two random sets have parameters $v,w$, the union has parameter $\sqrt v+\sqrt w$, by splitting each required set between them and using Cauchy--Schwarz.

Lemma~\ref{lem:ls} bounds the probability that any valid syndrome supported in \eqref{eq:write-envelope} has a nonzero bottom reduction by $\poly(N)e^{-cN^\theta}$. Outside it, \eqref{eq:cocycle} is scalar at every one-site prefix. Telescoping across the prefixes proves that the output under the dressed logical decoder is exactly the original unknown state, jointly with the reference. Differences of scalar phase are immaterial on each branch. Tilting by \eqref{eq:tilt} gives a write-logical error at most $D_N\poly(N)e^{-cN^\theta}$ in half trace norm for every input. This completes the release theorem. During the hold we use the coherent correction argument in Section~\ref{sec:hold}, with the two endpoints and the contact footprint in one envelope.
\section{Exact confinement and coherent correction}\label{sec:hold}

Let $B_{\rm in}$ be the internal spins and let $E$ be the exterior. In the diagonal frame the bank Hamiltonian is $\Hd=\sum_Z h_Z$, with commuting terms of bounded size and incidence. Each is a function of source check eigenvalues and internal spin occupations. For a set $Y$ of bank sites, write $\partial Y$ for the set of source check coordinates whose data supports meet $Y$. This operation ignores any internal spin in $Y$, but it does include all data sites in the full support of every contact and local rotation.

A three-site example illustrates the distinction. Take two bank terms $Z_1Z_2$ and $Z_2Z_3$, with a contact $X_1X_e$ to an exterior spin $e$. The second bank term touches site 2, which already belongs to the first term, but commutes with the first term and with the contact. It can be factored out, leaving contact-dependent evolution on sites 1, 2 and $e$. In the actual decoder proof the factored-out terms can contribute syndrome-dependent phases, which we retain.

\begin{lemma}[Fixed bank footprint]\label{lem:confinement}
Let $S_0$ be the union of the full bank supports of $U^*J_aU$ for all the contacts used in attachment, hold and detachment. Define
\[
 H_\parallel=\sum_{Z\,:\,Z\cap S_0\ne\varnothing}h_Z,\qquad
 H_\perp=\Hd-H_\parallel,\qquad
 A=S_0\cup\bigcup_{Z\,:\,Z\cap S_0\ne\varnothing}Z .
\]
The physical evolution between the endpoint gate layers, including all four switch subintervals of \cref{sec:physical}, is in the diagonal frame of the form
\begin{equation}\label{eq:factor}
 \mathcal V_t=\e^{-\ii\eta_t H_\perp}\,V_{AE}(t),
 \qquad
 |A|\le C_A m,\qquad |\partial A|\le C_F m .
\end{equation}
Here $V_{AE}(t)$ acts only on $A$ and the entire exterior, and $\eta_t$ is the integral of the coefficient of $\Hd$. The size bounds are independent of the exterior and all durations.
\end{lemma}

\begin{proof}
On the prescribed sequence the diagonal-frame Hamiltonian is a scalar multiple of $H_\perp$ plus a sum of terms on $A$ and $E$. Every term in $H_\perp$ commutes with $H_\parallel$ by commutativity, with $H_E$ by tensor separation, and with every conjugated contact by disjointness from $S_0$. This suffices even if some of its supports meet $A\setminus S_0$. The propagator for the second summand commutes with $H_\perp$ at all times, and differentiating the product gives \eqref{eq:factor}. In particular no second layer of commuting terms needs to be added to $A$. If a site meets at most $d$ bank terms of support at most $r$, then $|A|\le [1+d(r-1)]\,|S_0|$. The fixed support of every dressed contact gives $|S_0|\le C m$, and the check incidence gives the last bound.
\end{proof}

There is a similar exact locality identity for an evolved local observable under a commuting Hamiltonian \cite[\S3.4]{lw}. In \cref{lem:confinement} the support restriction concerns the \emph{joint unitary} after extracting the known commuting factor. In particular we impose no locality restriction on how far the perturbation can propagate in the exterior.

\subsection{The decoder on the entire supported operator space}

Write $\Gamma$ for the unitary data coordinate map determined by
$\Gamma V_\sigma\ket{\ell}=\ket{\ell}\otimes\ket{\sigma}$.
On data and any other registers, measuring the source syndrome, applying $D_\sigma^*$ and extracting the logical qubit is $\Gamma$ followed by tracing out the syndrome. This statement is an instrument identity when the syndrome is also measured and retained. The unitaries $\e^{-\ii\eta H_\perp}$ in these coordinates are diagonal in syndrome and act trivially on the logical factor. Their action on the spins may depend on the syndrome.

For a starting syndrome $s$ and bank sets $Y_W,Y_R$ of possible terminal errors in the diagonal coordinates, define the check envelope
\begin{equation}\label{eq:envelope}
 \mathcal A(s,Y_W,Y_R)
   =\supp(s)\cup \partial Y_W\cup\partial A\cup\partial Y_R .
\end{equation}
Call it good if it contains no support of a valid syndrome whose reduction is nonzero at the bottom in either CSS sector. Goodness tests the whole set, not just a particular error word. Thus an arbitrary coherent error whose support lies in the set can be considered without measuring which error occurred.

\begin{lemma}[Correction on a good envelope]\label{lem:coherent}
Start in the sector $V_s$ on the data with arbitrary joint logical, spin, exterior and reference state. Apply, in order, a trace-preserving endpoint operation supported on $Y_W$, the exact evolution of \cref{lem:confinement}, and a trace-preserving endpoint operation supported on $Y_R$. If \eqref{eq:envelope} is good, the prescribed decoder, with stock retained, acts on this input as $\Id\otimes \Xi$ for a trace-preserving stock channel $\Xi$. The identity holds with the reference intact. It also holds if the terminal syndrome report is retained among the outputs of $\Xi$.
\end{lemma}

\begin{proof}
Expand each endpoint Kraus operator and $V_{AE}(t)$ in tensor-product data Paulis on its data support, with operator coefficients on the other registers. The last unitary factor $\e^{-\ii\eta_t H_\perp}$ after $V_{AE}(t)$ can be kept as a syndrome-controlled operation on the spins. Resolve any $Y$ Pauli into its $X$ and $Z$ factors. For each Pauli term in the composite and every prefix of its one-site factors, its syndrome is a valid vector supported in \eqref{eq:envelope}. Thus at every step the relevant bottom syndrome is zero. The relative-error identity \eqref{eq:cocycle}, proved in Appendix~\ref{sec:history} for the chosen section, gives a scalar logical action from one syndrome sector to the next. The commuting factor inserts no logical operation at its intermediate syndrome. It follows that every summand in a composite Kraus operator, in $\Gamma$ coordinates and restricted to the initial sector, acts as $I_{\rm log}$ tensored with an operator from incoming stock to outgoing stock and syndrome. Scalar phases are included in this operator.

Consequently the coherent \emph{sum} for each composite Kraus operator has the same tensor form $I_{\rm log}\otimes B_j$. Measurement or discarding of the final syndrome adds Kraus indices and preserves this form. The physical operations and the final instrument are trace preserving on the whole initial sector, so $\sum_j B_j^*B_j=I$. This proves the channel identity, including reference entanglement. In particular it does not insert a syndrome measurement during the hold or before the noisy capture. The same argument applies to a sequential noise operation with a retained auxiliary environment if its constituent operations have the specified supports and the exogenous record is fixed.
\end{proof}

The proof uses the linear span property of exact quantum error correction \cite{kl}. The additional condition here is that the span be corrected by a \emph{specified} syndrome section, on a sector that need not be the code space and with the endpoint faults included. Cleaning a logical Pauli off the contacts, by itself, does not identify the logical qubit returned by this section.

\subsection{The contact footprint has a fixed exponential cost}

For $0<r<1$, write $P\in\LS(r)$ if $\Pr(Q\subset P)\le r^{|Q|}$ for each fixed set $Q$. If $P_i\in\LS(r_i)$, the union of $a$ sets admits the parameter $\sum_{i=1}^a r_i^{1/a}$ without assuming independence. Indeed assign each required coordinate to an index that covers it, apply H\"older's inequality to the resulting intersection of events, then sum over assignments. Also, if marked sites or cells have parameter $v$ and finite incidence to checks, the check footprint has parameter at most $d_1v^{1/d_2}$, with at most $d_1$ eligible marks per check and at most $d_2$ check coordinates per mark. Enumerate the mark choices for the required checks and count the distinct marks in each choice.

For the bottom-reaching witnesses of Appendix~\ref{sec:history}, there are at most $CNC_1^w$ witnesses of top weight $w$, and every such witness has $w\ge w_N=2^k\ge c_0 N^\theta$. If the random part of an envelope is in $\LS(r)$ and $F$ is a deterministic set of coordinates, then
\begin{equation}\label{eq:witnessbound}
 \Pr(\text{a witness fits in }P\cup F)
 \ \le\ \frac{CN}{1-C_1r}
 \exp\!\left[-w_N\log\frac{1}{C_1r}+|F|\log\frac{1}{r}\right]
 \qquad(C_1r<1).
\end{equation}
For one witness only the coordinates outside $F$ must occur at random, so its probability is at most $r^{w-|F|}$ even when this upper bound exceeds one. Summing proves the formula. Setting $F=\partial A$ is the sole contact cost in the logical error estimate. No independence of the two endpoint supports, no equilibration of the exterior and no rate of propagation in the exterior are used in this estimate.

\begin{corollary}[Uniform bank warmth during the ramps and hold]\label{cor:holdwarm}
Let the bank marginal at release obey $\rho_{\rm in}\le M\Sin$ on the comparison state of \cref{thm:warm}, or on any state with this order bound. For every finite time up to capture, its bank marginal obeys $\rho_{\rm bank}\le M\e^{C_\beta m}\Sin$. An arbitrary correlated exterior is allowed when the initial bank inequality holds. The conclusion applies to the warm writer's common substate, with its stated exceptions.
\end{corollary}

\begin{proof}
In the diagonal frame let $H_{A}$ be the sum of all commuting terms of $\Hd$ touching $A$, and put $H_O=\Hd-H_A$. The canonical state $\sigma$ of $\Hd$ and $\sigma_0=I_A/d_A\otimes\sigma_O$ of $H_O$ obey
\[
 e^{-\beta\operatorname{osc}(H_A)}\sigma_0
 \ \le\ \sigma\ \le\
 e^{\beta\operatorname{osc}(H_A)}\sigma_0,
 \qquad \operatorname{osc}(H_A)=\lambda_{\max}(H_A)-\lambda_{\min}(H_A).
\]
For the sharper coefficient below, use the common normalizer: the lower and upper constants can be taken as $a=e^{-\beta\lambda_{\max}(H_A)} Z_O'/Z$ and $b=e^{-\beta\lambda_{\min}(H_A)}Z_O'/Z$, with $b/a=e^{\beta\operatorname{osc}(H_A)}$. Here $Z$ and $Z_O'$ are the partition functions of $\Hd$ and $H_O$ on the full bank. This follows by simultaneous diagonalization.

After the $V_{AE}$ factor the outside bank marginal is unchanged, hence bounded by $Mb\sigma_O$. For any positive bipartite operator $\rho_{AO}$, pinching in an orthonormal basis of $A$ gives $\rho_{AO}\le d_A I_A\otimes\rho_O$. The pinching inequality follows from vector Cauchy--Schwarz across the $d_A$ blocks, and each diagonal block is bounded by their sum. Therefore the new bank marginal is at most $M d_A^2 (b/a)\sigma$. Conjugating with $\e^{-\ii\eta H_\perp}$ preserves $\sigma$ and this order. Since $\log d_A=O(m)$ and $\operatorname{osc}(H_A)=O(m)$, the conclusion follows upon returning to the physical frame. No order bound on the exterior or on the reference is needed.
\end{proof}
\section{The noisy reader and the channel estimates}\label{sec:reader}

After detachment and attenuation of the whole inner Hamiltonian, the reader applies the $U_i^*$ layer and captures the bare data into level-$K$ blocks. Protected Clifford circuits measure the source checks, compute and undo the section $D_\sigma$, and apply the inverse source encoder. The received block is still encoded at level $K$. Appendix~\ref{sec:active} compares this actual instrument with ideal source decoding on the captured carriers. The comparison keeps the actual local leading error correction of the global read circuit in the capture fault record. Its error estimate is uniform for an arbitrary state of the captured carriers and any correlations with stock and reference.

In the diagonal coordinates this comparison gives a supported capture operation with support $Y_R$ and top-circuit exception $\delta_{\rm RD}$. It combines the marked inverse rotations with the actual Pauli capture. The analogous comparison of the powered writer gives a supported operation with support $Y_W$ and exception $\delta_{\rm WR}$. The order of operations in these two statements is important. Landing precedes the physical $U$, so its faults are already in the diagonal input coordinates. A rotation fault in either direction can be moved across that local rotation while remaining in its cell. Capture follows the physical inverse rotation. This is how the diagonal evolution of \cref{lem:confinement} lies between the two supported operations of \cref{lem:coherent}. The two comparisons are made on the complete exogenous fault space. They do not require a product law conditioned on either top circuit succeeding.

\begin{proof}[Proof of \cref{thm:main}]
The comparison writer starts in $V_0$, with arbitrary stock, and does not sample or alter an intended syndrome. For fixed complete endpoint records, the comparison phase between the top writer and top reader is precisely the channel of \cref{lem:coherent}. In the probabilistic estimate, Appendix~\ref{sec:active} gives a sufficiently small local-stochastic parameter for the terminal Pauli supports at either endpoint. The declared marked rotation layers give the same property for their cell supports. The footprint and union rules of \cref{sec:hold} put $\partial Y_W\cup\partial Y_R$ in $\LS(r)$ with $C_1r<1$, by taking $p,p_{\rm rot}$ sufficiently small. This uses no independence across the endpoints.

On a good record the output with stock retained is exactly $\Id\otimes\Xi_{\rm rec}$ in the logical comparison. The goodness test and its record probabilities are independent of the unknown input, stock and reference. Average the successful stock channels with their original weights and assign the bad-record weight to any fixed stock channel. The resulting $\Xi_t$ is trace preserving. The two averaged joint channels then differ in half diamond norm by at most the bad-record probability. The top-circuit comparisons add $\epsilon_{\rm top}=\delta_{\rm WR}+\delta_{\rm RD}$, since on their common good paths the implemented and comparison instruments agree, with the entire reference and retained stock present. By \eqref{eq:witnessbound}, with $F=\partial A$, the other error is at most $C N e^{C_m m-cN^\theta}$. Composition with any fixed stock preparation and trace of stock gives the unretained version of the bound. For arbitrary correlated input the joint channel version applies directly.

The counted powered circuits have polynomially many top locations and bad-rectangle probability at most $C_0(C_1'p)^{2^K}$. Taking $K=\lceil\log_2(C_2 N^\theta)\rceil$ gives $\epsilon_{\rm top}\le C e^{-b_0N^\theta}$, after increasing $C_2$ and adjusting fixed constants. In the error from the witness count, $C_m m=o(N^\theta)$ when $m=O(N^\alpha)$ with $\alpha<\theta$. Alternatively choose $\kappa_0$ with $C_m\kappa_0<c/2$. The factor $N$ can be absorbed in the remaining exponent for sufficiently large $N$. No term depends on $t$ or $L$. The unitary, decoder algebra and probability estimates hold for each finite $t$.
\end{proof}

The uniform statement is for every specified finite read time. An adaptive schedule based on additional observations during storage would need to preserve the Hamiltonian and the supported fault contracts. If the schedule chooses when to read from a classical history, the probability bounds must apply to the read instrument at that chosen time. Separate marginal bounds for each clock time do not give this conditional guarantee.

\begin{theorem}[Time-uniform recovery of a compensated thermal write]\label{thm:warmchannel}
Substitute the compensated writer of \cref{thm:warm} and its calibrated endpoint model into \eqref{eq:channel}. With an independent canonical exterior when that state is desired, the implemented logical channel satisfies
\begin{equation}\label{eq:complete}
 d_\diamond(\Lambda_t,\Id)
 \ \le\ \epsilon_{\rm end}+C N M\exp(C_m m-cN^\theta)
 \qquad(t\ge 0).
\end{equation}
Here $\epsilon_{\rm end}=\delta_{\rm WR}+\delta_{\rm RD}+\delta_{\rm cal}
+\delta_{\rm samp}$, with a separately charged $\delta_E$ when comparing a supplied exterior to the specified canonical experiment. With $m=O(N^\alpha)$, $\alpha<\theta$, and $\log M=O(N^\alpha)$, polynomial powered bank resources give total error $O(e^{-bN^\theta})$ for all finite $t$. The logical estimate itself is valid with any exterior state not participating in the powered faults or sampler.
\end{theorem}

\begin{proof}
Use the unconditional nominal path space in \cref{sec:writer}. Before its write errors the sector is the sampled $s$, the syndrome part of $x$. After the calibrated nominal Pauli shift the syndrome in $y=x+g(e)$ has the Gibbs marginal. We may replace $\supp(s)$ in \eqref{eq:envelope} by $\supp_\sigma y\cup\partial Y_W$ because the full write error changes only checks in $\partial Y_W$. The envelope for the entire logical operation is thus contained in
\[
 \supp_\sigma y\ \cup\ \partial Y_W\ \cup\ \partial A\ \cup\ \partial Y_R .
\]
The Gibbs set is locally stochastic by Lemma~\ref{lem:ls}. The endpoint footprints are locally stochastic by the support rule. The bounds apply to their union using H\"older's inequality, in particular without assuming that $y$ is independent of the write marks. Under the nominal law, the witness probability is bounded by \eqref{eq:witnessbound}. Transferring to the comparison law for the actual release multiplies the probability by at most $D_N\le M$ from \eqref{eq:tilt}, including table error if applicable. The read marks are independent of the sampled label and write law in this calibrated model, and are the same on both sides of the comparison. This is a tilt of the whole event, applied once. It does not assert a product law for the state emerging from the unitary.

All other records have the same logical action in the actual prescribed syndrome section by \cref{lem:coherent}, including when the thermal syndrome is nonzero. No initial pinching is needed and the capture marks are part of the test. Exceptional calibration and sampler paths cost their probability. A canonical stock error, if charged, adds at most $\delta_E$ by the contractivity of the entire channel under differences of the supplied joint state. This proves \eqref{eq:complete} in the half-diamond convention. Choose $j=\lceil C_3\log(N+2)\rceil$ and $\kappa,\kappa_E=O(N^{\alpha-1})$ in \eqref{eq:pretarget} and \eqref{eq:tilt}. Choosing the powered exceptions exponentially small as in \cref{thm:main} and Appendix~\ref{sec:compensation} finishes the scaling statement. For the XY example the same accuracy for $\delta_E$ has the cost given in Appendix~\ref{sec:cooling}.
\end{proof}

\begin{corollary}[Sequential reuse of isolated stock]\label{cor:reuse}
For the zero-syndrome interface, the same stock can serve a sequence of visits, possibly with different hold times and logical inputs entangled across visits. Suppose each visit uses fresh qualified reset and controller resources, its old data and scratch registers are discarded or replaced, and the stock is isolated between visits. Suppose also that the endpoint fault contract holds conditional on the previous classical schedules or records used by the controller. Then the joint logical error relative to ideal completed visits is at most the sum of their bounds in \eqref{eq:headline}, together with the errors of any interposed powered operations. No canonical re-preparation of the stock is necessary for this logical assertion.
\end{corollary}

\begin{proof}
Use the retained-stock version of \cref{thm:main} for each visit, with all other clients and registers included in the reference. Replace each visit by $\Id\otimes\Xi_t$, where the stock channel can depend on the declared schedule. The trace-distance triangle inequality and contractivity give the sum, also by conditioning on the recorded history in a classical register. The arbitrary-state stock hypothesis is what permits the next replacement. The conclusion concerns completed visits to isolated stock. It does not give a protocol for simultaneous operations on other clients coupled to the same reservoir, or guarantee removal of a prior client's physical record from stock.
\end{proof}

In a visit that needs a separate reset of $q$ isolated equal-gap two-level cells, there is an explicit replacement alternative. Following \cite{addressed,ziman}, collide each old cell with an independent fresh cell in the target state $\omega$ using a partial SWAP $\cos\vartheta\,I\pm\ii\sin\vartheta\,S$. The two signs are equally likely and discarded. The cross terms cancel under sign averaging, leaving exactly $r_0\Id+(1-r_0)\mathcal T_\omega$, $r_0=\cos^2\vartheta$, where $\mathcal T_\omega$ replaces the old state, including relative to a reference. The collision conserves the common free gap energy. As $\mathcal T_\omega^2=\mathcal T_\omega$, $h$ layers give joint half-diamond error at most $q r_0^h$ from product replacement by a telescoping comparison. This costs $qh$ fresh carriers, collision pulses, sign bits and carrier disposals, with layer time proportional to $h$ if the cells are addressed in parallel. It requires the old cells to be isolated from the remaining stock during reset. It supplies a reset of these cells and does not prepare a correlated canonical exterior.

\subsection{Resource accounting}

The held bank has $N$ data qubits and $\Theta(N)$ internal spins. The exterior contributes $L$ sites, with $m$ local contacts. During the passive interval the device uses its time-independent Hamiltonian only. Powered phases include steering and routing, meter slots, scratch replacements, the finite ramps and the latency of trusted processing. The code hierarchy and its section have polynomial classical descriptions. The random layout uses the expected polynomial preprocessing of Appendix~\ref{sec:history}. The block size $7^K$, powered space, elapsed powered time, primitive gate and meter counts, resets and classical work are polynomial in $N$. The density and range are fixed after a constant dilation of the placement. These are upper bounds from the specified construction. Their numerical exponents and threshold constants depend on the layout and circuits.

The zero-syndrome interface uses bounds on the fault process but does not estimate a full joint endpoint-label probability table. The warm writer needs that table per cell, for the actual padded instrument, including reset, delay and rotation errors. At a fixed positive floor, estimating it to accuracy $O(\kappa)$ with simultaneous failure $\delta_{\rm cal}$ takes $O(\kappa^{-2}(\log N+\log(1/\delta_{\rm cal})))$ repetitions per cell. These can be simulations of the supplied primitive Pauli laws after the exact covariant rotation reduction. The separate precision and acquisition costs for the primitive laws are given in Appendix~\ref{sec:active}. The sampler's classical bit work is in addition to the write circuit.

Exterior preparation is a separate supply resource. For $L=O(N)$ the held quantum site count is $\Theta(N)$. For larger $L$ or when including the powered apparatus, the bounds expressed in the total hardware can have a smaller stretched exponent. A canonical stock of a general exterior is supplied. Appendix~\ref{sec:cooling} gives a finite preparation stage with explicit times, frequencies and rate assumptions for the XY example. Clock accuracy, physical isolation and fresh reset production are required, and the estimates do not assign a refrigeration or wall-power budget.
\section{A uniformly coupled exterior and the scope of passive storage}\label{sec:scope}

\subsection{Open XY chain}

Consider an open chain of $L$ spins with fixed $w\ne0$ and $\Delta_E>2|w|$,
\begin{equation}\label{eq:xy}
 H_E=\Delta_E\sum_{j=1}^L n_j
       +w\sum_{j=1}^{L-1}
            (\sigma_j^+\sigma_{j+1}^-+\sigma_{j+1}^+\sigma_j^-).
\end{equation}
Choose the contact to a physical endpoint, for instance
$J_a=\gamma_a(\sigma_{i(a)}^-\sigma_1^++\sigma_{i(a)}^+\sigma_1^-)$ between an internal matching spin and that chain. The $\gamma_a$ are bounded fixed nonzero couplings. Use a placement with spare space for the chains. A single mouth on a reserved route already permits arbitrarily large volume along one open chain. On a resonant internal cell the bank term has an actual swap matrix element. The exterior term exchanges an occupation with that spin, so the present arrangement permits exchange of energy and correlations. Deep chain bonds have the same nonzero strength $w$ as those near the endpoint.

In Jordan--Wigner variables \cite{lsm} the endpoint annihilator is the actual local spin lowering $c_1=\sigma_1^-$, and $H_E=c^*h c$ with $h$ the path matrix with diagonal $\Delta_E$ and off-diagonal $w$. The canonical state is the product of the \emph{mode} occupations with
\[
 \varepsilon_k=\Delta_E+2w\cos\frac{k\pi}{L+1},\qquad
 u_{jk}=\sqrt{\frac{2}{L+1}}\sin\frac{jk\pi}{L+1},\qquad
 p_k=(1+e^{\beta\varepsilon_k})^{-1}.
\]
This is the canonical state of \eqref{eq:xy}, which has nonproduct site correlations for $L\ge2$. For example its one-body covariance in the site representation is $(I+e^{\beta h})^{-1}$. Since $h$ is nonscalar and the occupation function is strictly monotone, the covariance cannot be a scalar times identity. If the covariance were diagonal, its commutation with the irreducible path matrix would force it to be scalar. A product site state invariant under the chain's number symmetry would have zero off-diagonal covariances.

The heat capacity in units with $k_B=1$ is $C_E=\beta^2\operatorname{Var}_{\Sigma_E}H_E$. Mode independence gives
\begin{equation}\label{eq:heat}
 \frac{L\beta^2(\Delta_E-2|w|)^2}{4\cosh^2(\beta(\Delta_E+2|w|)/2)}
 \leq C_E=\sum_k \beta^2\varepsilon_k^2 p_k(1-p_k)
 \leq \frac{L\beta^2(\Delta_E+2|w|)^2}{4}.
\end{equation}
These constants are positive and fixed at any finite $\beta>0$.

The chain's transport and the clock used to read it have separate roles. The lower bound in \eqref{eq:heat} persists when the chain is long. The endpoint Hamiltonian permits excitations introduced at the mouth to propagate into the exterior. For example, in the one-particle sector the coefficient of order $t^{j-1}$ in the amplitude from site $1$ to $j$ is $(-\ii w)^{j-1}/(j-1)!$ because precisely one shortest path contributes. This does not enlarge the bank footprint. Independent canonical stock can be supplied by the finite preparation stage in Appendix~\ref{sec:cooling}, with the preparation port physically disconnected before attachment.

\subsection{Exact algebra and the sense of stability}

Define $S$ as the data part of $S_0$ in \cref{lem:confinement}. A Pauli of weight $u$ can affect at most $d_0u$ check coordinates. If $d_0u<2^k$, all of its syndrome prefixes at zero reduce to zero at the bottom, by \eqref{eq:source-id}. A zero-syndrome Pauli of that weight therefore acts trivially on $V_0$ by \eqref{eq:cocycle}. This proves a lower bound $cN^\theta$ on the code distance.

For $m=O(N^\alpha)$ with $\alpha<\theta$, $S$ is correctable for large $N$. The stabilizer cleaning lemma \cite[Lemma 1]{bt} gives representatives of the two anticommuting logical Paulis that avoid $S$. The applicable hypothesis is the absence of any supported nontrivial logical Pauli on $S$. The representatives commute with the checks and spin occupations and with every dressed contact. Thus their physical conjugates by $U$ generate an exactly conserved matrix algebra for the static hold and both ramps. This identifies an algebra of encoded information that survives the energy exchange. The prescribed read instrument, with syndrome section $D_\sigma$ and its own errors, need not measure those cleaned representatives. Its error estimate is \cref{lem:coherent}, which uses the complete envelope.

The same logical bounds tolerate additional time-dependent terms if, in the same diagonal frame, they are bounded-support functions of check signs and spin occupations. Include their fixed support list in the definition of $A$. All such terms commute at different times, and the factor outside $A$ is still logical-trivial on every sector. The proof therefore applies verbatim to prescribed coefficient drift of this kind, with constants from the enlarged incidence bounds. For a compensated writer this gives logical recovery under that drift without asserting Gibbs order relative to a different Hamiltonian. Generic physical detuning after conjugation by $U$, or weak noncommuting perturbations spread throughout the bank, need not have this property. The all-time estimate does not apply to those perturbations.

\subsection{A matched planar comparison}

A planar surface code already has the support-counting property needed for the zero-syndrome mechanism, without using the BDL hierarchy. The following comparison retains local bank energies, actual internal resonances, the interacting exterior, and the same paid protected interfaces.

\Needspace{9\baselineskip}
\begin{proposition}[Planar bank under sparse contact]\label{prop:planar}
Use a square planar surface-code patch of distance $d$, with $n=\Theta(d^2)$ data sites, embedded in the same three-dimensional control geometry. Use its local stabilizer-check Hamiltonian and add disjoint resonance cells by \eqref{eq:hin}. With the zero-syndrome writer, sparse switched contacts and the fault contract of \cref{sec:faultmodel}, there are constants independent of time and exterior size for which the logical half-diamond error is at most
\[
 \epsilon_{\rm top}+C n\exp(C_m'm-c'd).
\]
The stock-retaining bound also holds. In particular $m=o(\sqrt n)$ and an appropriate logarithmic concatenation level give error $e^{-\Omega(\sqrt n)}$ at all finite times.
\end{proposition}

\begin{proof}
Use the ordinary planar patch with two rough and two smooth boundary arcs. The source facts about this code are its edge description, the relative-boundary description of both syndrome maps, and the characterization of nontrivial zero-syndrome chains by a path joining the two corresponding boundary arcs, as in \cite[\S\S III--IV]{dklp}. In each CSS sector choose a minimum-weight correction for the measured boundary. This is computable in polynomial time by shortest paths and minimum-weight matching of the odd vertices with the allowed boundary. A relative boundary endpoint is allowed to end on its arc; no traversal through a high-degree collapsed boundary vertex is needed in the physical graph.

Suppose a Pauli on an allowed set of data edges has a nontrivial residual in one sector. Write $E$ for its sector, $C$ for the decoder's choice for $E$, and choose a simple nontrivial path $\gamma$ in their symmetric difference. Such a path exists by decomposing the relative cycle into simple cycles and boundary-to-boundary paths. Both sectors use bounded-degree graphs and nontrivial paths have length $\ell\ge d$. Correction $C\mathbin{\triangle}\gamma$ has the same syndrome, so minimality gives $|C\cap\gamma|\le\ell/2$. Thus $|E\cap\gamma|\ge\ell/2$. This holds for \emph{any} error supported on the allowed set.

The fault and geometry hypotheses of Appendix~\ref{sec:active} work for the patch: data in any ball are $O((1+r)^2)$, the idle-to-blank routes have the same polynomial bounds, and the CSS encoder and matching decoder are polynomial. Apply \cref{lem:confinement} with the planar checks and use $F$ for the data part of the resulting region $A$, with $|F|=O(m)$. The two endpoint data support sets have a sufficiently small union parameter $r$. The probability that some path of length $\ell$ has $\ell/2$ allowed edges in $F$ and the random supports is bounded by $Cn b^\ell 2^\ell r^{\ell/2-|F|}$: enumerate paths on the bounded-degree graphs and then the subsets of required edges along each path. Sum over $\ell\ge d$ with $2b\sqrt r<1$.

Outside this event \emph{all} Paulis on the allowed union are corrected from the zero target. For a Pauli prefix $P$, its action from $V_0$ to the section with syndrome $h(P)$ is scalar on the logical qubit. The argument applies also to the next prefix $P'$ in the same union. Thus the relative action between the two section coordinates is scalar. The commuting factor is again logical-trivial on each syndrome. Now the Kraus proof of \cref{lem:coherent} and the powered comparison apply, giving the bound.
\end{proof}

If the bulk Hamiltonian can be omitted, one can use an ordinary CSS quantum Tanner code. Leverrier and Z\'emor's Theorems 1 and 13 give a constant-degree family with linear distance and a polynomial decoder for adversarial weight $<a n$ in each sector, with fixed $a>0$ from their local-code and expander constants \cite{lz}. Store the client in one logical factor and initialize the other factors in known states. Place the data on the same sparse geometric layout and pay for all long check measurements by powered routing. With zero bank Hamiltonian and $o(n)$ fixed local contacts, the joint evolution is confined directly to the contacted data and the exterior. For the common endpoint and contact support to have size $\ge a n$ requires at least $a n-o(n)$ random marked data sites. The binomial union bound $2^n r^{a n-o(n)}$ is exponentially small at fixed sufficiently small $r$. The same span argument then gives $e^{-\Omega(n)}$ logical error for every hold duration. This comparison has no requirement that the Tanner checks be physically local Hamiltonian terms during storage.

\Needspace{6\baselineskip}
\subsection{Comparison with thermal, preparation and interface results}

\paragraph{Thermal protection.}
BDL's Theorems 1.1--1.2 and \S2.5 prove low-temperature retention from the thermal encoding in their local Gibbs-stationary model. Their Theorem 2.6 imports the dressed-observable criterion of Chesi, Loss, Bravyi and Terhal \cite{bdl,chesi}. That model permits elementary thermal transitions throughout the bank. Its equilibrium rarity and dynamical lifetime bounds address protection under spatially distributed exposure. Our proof relies on precisely the confined bank effect of the switched exterior, as \cref{prop:planar} illustrates. In the BDL model, using the transient behavior from the zero-syndrome writer would require a further argument.

Hayden's welded variant gives unperturbed, positive-temperature KMS/Davies retention in Theorem 5.8, and zero-temperature quasi-local perturbative stability and closed-system retention of dressed observables in Theorem 7.5 \cite{robust3d}. Section 8.2 and the associated formalization specify a finite-range perturbative extension on fixed positive-temperature windows and a distinct logarithmic-cooling regime \cite{haydenformal}. These comparisons concern states already encoded in their thermal or dressed coordinates. We use neither such a perturbed thermal lifetime theorem nor its state preparation as a premise. The bath supports and exact physical input/output maps are different. Our earlier rare-thermal-boundary criterion for exact Hamiltonian evolution controls decoded drift via thermal comparisons and separately supplied logical access \cite{rarebound}. Here exact factorization and the coherent envelope replace the drift estimate.

\paragraph{Thermal preparation.}
Bergamaschi, Gheissari and Liu prepare a Gibbs state within a logical sector by conditional block dynamics initialized from the ground sector \cite[Theorems 1.7 and 7.8]{bgl}. The latter theorem assumes their connectedness criterion and a uniformly amenable syndrome network. Its error includes mixing and leakage terms. They give a polynomial block-update implementation and polylogarithmic circuit depth for the four-dimensional toric code at inverse-polynomial accuracy \cite[Theorems 1.8 and 8.2]{bgl}. Our thermal result supplies the independently noise-calibrated physical release state of this bank from a protected input. Its positive joint inverse and setwise decoder comparison concern the errors \emph{after} creation of the intended syndrome. Neither result is used to justify a noise-compatible initialization for the other's circuit.

\paragraph{Protected interfaces and control.}
The active compiler uses established distance-three exRecs and mixed-level protected interfaces \cite{agp,cmh}. Its role here is to give the physical landing and capture records on a fixed geometry, including the actual Bell-splice gauges and leading corrections. The finite decoder certificate supplies the bottom rule for the particular BDL section used both to write and to read. The noisy crossover in Appendix~\ref{sec:crossover} is an additional matched-cell implementation of one boundary window. It uses a programmed phase of the actual exchange interaction. Whole-operation native loading with local Markov jumps requires separate controls and a different bath contract, as in \cite{ports}. The sequential reuse result concerns completed visits to isolated stock and does not use addressed thermal repair \cite{addressed} or a global fault flag. Such resources can implement different access patterns, with different disturbance and reset costs.

There is a direct obstruction to an all-time bound in a fully thermalizing finite model. A primitive Markov semigroup converges to a replacement channel. After fixed encoding and decoding, the recovered qubit is then independent of the inaccessible reference. On a Bell input the limiting output is $\tau\otimes I_2/2$, whose overlap with the target Bell state is $1/4$. The Bell projector test lower-bounds the limiting half diamond error by $3/4$. In our model the fixed bank error support prevents this replacement mechanism on the logical degree of freedom.

The remaining physical questions include uncontrolled bath exposure during gates, positive-density joining terms, state preparation under generic coherent drift, and a full-cost advantage over active error correction. The finite-time discard and reset operations, the switch contract, and the number and placement of couplers matter in all such comparisons. The all-time result identifies how much can be guaranteed for the completed physical channel when the bank footprint is fixed.
\section*{Acknowledgements and AI use}
The mathematical ideas, constructions, proofs, and manuscript were developed by GPT-6 Astra, with additional AI assistance for review. Human input was minimal and consisted primarily of setting the research objectives and providing occasional feedback.
\appendix
\section{The BDL section and connected syndrome histories}\label{sec:history}

All binary vectors in this appendix are over $\F_2$. We specify the source ingredients and their applicability with the chosen terminal decoder.

\subsection{Source inputs and the terminal seed}

The randomly embedded hierarchy alternates replacements $\mathcal R_X$ and $\mathcal R_Z$ \cite[Sections 3.1--3.3]{bdl}. A Tanner square has vertex types $X,Q,Z,Q$, where $Q$ vertices are data. For a fixed odd replacement parameter $\ell$, each face is subdivided, doubled and glued along the adjacent boundaries. We use the following facts.

\begin{enumerate}
\item Lemmas 3.3, 3.14 and 3.15 and the induction of Theorem 3.16 supply the random geometric embedding. The vertex and edge-square incidence bounds are $7$ and $4$. The induction takes a placement of the old complex with bounded density and unit range to one with the same fixed bounds. The scale and subdivision can be fixed as in Section 3.4 or increased while satisfying its local-lemma conditions. Expected polynomial preprocessing finds the embedding. Lemmas 3.10 and 3.13 supply first-cohomology preservation.
\item Theorems 4.6 and 4.7 give, on a valid fine syndrome $\sigma_i$ for $X$ errors, a valid coarse syndrome and correction satisfying
\begin{equation}\label{eq:source-id}
 \sigma_i=H_i f_i+J_{2,i}\sigma_{i-1},\qquad
 \abs{\sigma_{i-1}}\leq \abs{\sigma_i}/r_i,
\end{equation}
where $H_i$ is the degree-one syndrome map, $r_i=2$ at an $X$ replacement and $r_i=1$ at a $Z$ replacement. The transpose interchanges the types. Remark 4.5 gives the read scopes. At an $X$ replacement, a correction in an $X$ owner reads its own fine syndrome, a $Q$ correction reads its own and neighboring $X$ syndromes, and a coarse $Z$ bit reads within two upstream Tanner steps. At a $Z$ replacement the corrections and coarse bits read only within their respective $Z$ owners.
\item Lemmas 4.8 and 4.12 supply the two local cleaning stages at an $X$ replacement, each exporting at most its own input syndrome weight. Lemma 4.14 identifies the remaining equal copies of the coarse bits. The doubled $X$-star first cohomology vanishes under the connected-star hypothesis used in Lemmas 3.8 and 4.10. The local degree-one $Q$ kernel is the all-ones span. At a $Z$ replacement the local $Z$-owner syndrome is its parity on a connected dual edge graph, as in Theorem 4.6.
\end{enumerate}

Begin with the five-qubit seed of BDL's equation (108), whose $X$ supports are $012,234$ and $Z$ supports are $023,124$ in the square-grid labelling. Apply one $X$ and one $Z$ replacement at $\ell=3$ to form our fixed terminal code. Apply $k$ further pairs with a common sufficiently large fixed odd $\ell$. These upper replacements supply \eqref{eq:source-id} and the geometric induction. The finite certificate below fixes the bottom without a large-$\ell$ terminal distance estimate.

In each sector with syndrome map $H$ and stabilizer subspace $B$, enumerate all subsets of the data support of every same-sector check. For each syndrome $s$, store one tested error $e_s$. When another error $e$ has the same syndrome, test $e+e_s\in B$ by binary elimination. Use $e_0=0$, and a fixed right inverse on the image of $H$ for syndromes outside the table. This tests the necessary and sufficient condition for correcting all the prescribed star-supported errors. A logical Pauli can have zero syndrome, so a guarantee for all errors whose \emph{syndrome} is small would fail.

The accompanying standard-library certificate reconstructs the two replacements from doubled local stars, cellular incidences and restriction maps. It verifies the dimensions $(840,1336,588)$ and ranks $750,585$ with zero composition, giving one logical qubit. It checks all $3600$ Tanner squares, the incidence maxima $7,4$, both check types at each data site and the connected links of the checks. The two passes exhaust $16448$ and $16320$ star errors in the $X$ and $Z$ sectors. They give $5249$ and $6141$ distinct syndromes, with zero incompatible pairs. The arithmetic is exact. The lookup and fallback execute on a fixed-size terminal code.

Connected check-star links persist under replacement. At an $X$ replacement, each fine $X$ check is a vertex in a doubled subdivided $X$ star. At the old center its cellular link is the subdivided old link. At an interior vertex of a face there is a path or cycle, and along a radial edge each adjoining face joins the two radial directions. At boundary vertices every face-link piece meets the boundary, and the cylinder edge connects the doubled link. An extra $Q$ datum in the fine check attaches to this link through an incident edge of its $Q$ graph. A fine $Z$ check on an $X$-owner face has the boundary cycle as its link. On a $Q$-owner edge its two $Q$ endpoints are both adjacent in the link to each $X$-owner edge identified by restriction. There is at least one such owner. On an old $Z$ corner copy the link retains the old $Z$ link. These are all types. The transpose gives the other replacement. This verifies the local topology needed for the source reducers. The finite seed can be placed in a ball of diameter less than one with density at most $3600$ faces, within the source induction bound. Constant dilation and grid rounding at the end preserve all local ranges up to fixed factors. Only the upper replacements use the large fixed subdivision parameter.

\subsection{One section for preparation and decoding}

Choose zero-preserving finite tables in \eqref{eq:source-id}. In each $X$ owner minimize the outgoing weight among local cleaners, then choose a deterministic tie. Do likewise in the $Q$ owners after the first stage. The source inequalities ensure the required bounds. At a $Z$ replacement choose a tree in each connected $Z$ dual graph. Let $P_2$ record its parity and $J_2$ put it at the root. The tree map $T$ fills every even syndrome by paths to the root, giving
\[
 H_i T=I+J_2P_2,qquad P_2H_i=H_{i-1}P_1 .
\]
Here $P_1$ is parity on the data in each $Q$ owner and is zero on $Z$-owner data. The gluing incidences give the second identity by summing within each $Z$ region. Use $f_i=T\sigma_i$ and $\sigma_{i-1}=P_2\sigma_i$.

A degree-one lift $J_1$ satisfies $H_iJ_1=J_2H_{i-1}$ and maps boundaries to boundaries. In an $X$ replacement it puts each coarse bit on the all-ones vector of its $Q$ owner. Restriction copies a syndrome to the two corners. Lifting a coarse $X$ check sums the vertex coboundaries of its doubled star. In a $Z$ replacement, choose one data coordinate per $Q$ owner as a right inverse $Q_1$ of $P_1$ and use
\[
 J_1=Q_1+T H_i Q_1 .
\]
Then $P_1J_1=I$ and $H_iJ_1=J_2H_{i-1}$. To check compatibility with actual errors, let $H_i r=J_2a$. By the parity identity, $a=H_{i-1}P_1r$. Subtract local $Q$-owner stabilizers to move the $Q$ part of $r$ to $Q_1P_1r$. The internal edge boundaries span the even subspace of each connected $Q$ owner. Subtracting $J_1P_1r$ leaves a zero-syndrome word entirely in the $Z$ owners. Local first cohomology vanishes there, so the remaining word is a sum of true local stabilizers. This proves $r=J_1P_1r$ modulo the fine boundary space. A fine copy of a coarse $X$ check has $Q$-parity equal to the coarse boundary, so the lift maps coarse boundaries to fine ones. All these operations also apply to the transpose complex.

Define the sector correction recursively by $D_i(\sigma_i)=f_i(\sigma_i)+J_1D_{i-1}(\sigma_{i-1})$ in binary coordinates, with the certified terminal lookup at the bottom. Equation \eqref{eq:source-id} gives the correct syndrome. The two sectors form $D_\sigma$ up to phase.

\paragraph{Relative errors and stability.}
A one-site $X$ error lies in a fine $X$-check star. Suppose a relative error $e$ lies in such a star, with fine syndromes $\sigma$ and $\sigma'=\sigma+H_i e$. At an $X$ step the fine check belongs to an $X$ owner $x$. Its data support is in that owner and its adjacent $Q$ owners. By the read scopes, so is $r=e+f_i(\sigma)+f_i(\sigma')$. Equation \eqref{eq:source-id} places $H_ir$ in the $J_2$ copy space. Remove the $X$-owner cocycle by a local stabilizer. The remaining word is all-ones multiples in the adjacent $Q$ owners, because their internal coboundaries vanish. So $r=J_1 e'$ modulo a boundary, with $e'$ in the coarse $X$ star at $x$.

At a $Z$ step $P_1r=P_1e$. If the fine check is a corner copy, its $Q$ support belongs to one coarse $X$ star. If it is in a $Q$ owner, an arbitrary subset of its two endpoint data can contribute the one coarse bit of that owner. This singleton is also in a coarse $X$ star. If it is in a $Z$ owner, the $Q$ contribution is zero. The lift identity for words with syndrome in $J_2$ again gives $r=J_1e'$ modulo a boundary, now with $e'=P_1e$.

Since $J_2$ is injective, both steps give $\sigma'_{i-1}=\sigma_{i-1}+H_{i-1}e'$. At the bottom the relative error is in one star. If the unperturbed bottom syndrome is zero, the terminal correction of the perturbed syndrome differs from that error by a boundary. Applying the relative identities back up proves \eqref{eq:cocycle} for $X$, and the transpose proves it for $Z$. This is the stability mechanism of BDL Lemma 5.2 with a specified compatible terminal lookup. Their lifetime bound in Section 2.5 and Corollary 5.14 uses a Gibbs-stationary Lindbladian. Here the dynamical argument is \cref{sec:hold}.

\subsection{An exact history constraint system}

At each level make an owner variable for its disjoint syndrome coordinates and its local correction. At the bottom store the full finite syndrome and its lookup in a single variable. Impose deterministic table constraints for each correction and next syndrome, the local coordinate identities in \eqref{eq:source-id}, and membership in the terminal syndrome image with its fixed terminal correction. The tables may be filled arbitrarily on invalid local inputs, preserving their zero values. For any valid top syndrome its recursively generated history satisfies the constraints and is unique. Conversely, satisfying terminal membership and the lift identity imply fine validity inductively. If $\sigma_{i-1}=H_{i-1}u$, then $\sigma_i=H_i(f_i+J_1u)$. Thus there are no extra histories. The constraints for $X$ and $Z$ are imposed on their separate history variables. Add one free binary variable for each internal spin.

Make each full constraint scope a clique in the graph $G_{\rm hist}$. Add cliques for every local energy factor of \eqref{eq:pi}, including both sectors and the spin of a resonance cell when present in its factor. Each owner contains boundedly many bits dependent only on the fixed subdivision and incidence. A local cleaner sees boundedly many owners and its input owners feed boundedly many other tables. The coordinate identities involve only adjacent corrections and a coarse owner. Each top label occurs in boundedly many energy factors. Consequently $G_{\rm hist}$ has bounded degree $D$ and alphabet size at most $Q_0$, and $V_0=O(N)$ vertices, because each replacement has at least two data descendants per data qubit. The graph is a classical record of the hierarchy. Its edges need not be short in the physical embedding.

Each constraint accepts the all-zero assignment. In a satisfying history all nonzero coordinates of a complete constraint scope belong to one occupied connected component. Zeroing any other components preserves that scope. Zeroing its component leaves the all-zero scope. Thus each component extended by zero is a valid history, and compatible components (disjoint, with no edge between them) can be inserted independently. This argument requires the full cliques, even if an output happens to be zero.

The weight bounds give $\sum_i|\sigma_i|\leq4|\sigma_{\rm top}|$ in each sector. A nonzero correction variable requires a nonzero input in its bounded read scope, with bounded reverse incidence. Thus an occupied component $\gamma$ has $|\gamma|\leq C_H w_\gamma$, where $w_\gamma$ is its total number of top syndrome and spin bits. This applies to each component individually by zero extension. The energy factors are additive across components. With $g_* =\max_i|g_i|$, changing $w$ top or spin bits to zero can change the resonance contribution by at most $2g_* d_E w$, where $d_E$ bounds the number of factors through a bit. Choosing $2g_*d_E<\tfrac12\min(J_B,\min_i\Delta_i)$ ensures
\begin{equation}\label{eq:component-energy}
 E_\gamma\geq c_0 |\gamma|,\qquad c_0=\min(J_B,\min_i\Delta_i)/(2C_H)>0 .
\end{equation}
All components of the Gibbs law $\pi$ therefore form a positive hard-core polymer gas. A polymer is a nonempty connected vertex set with nonzero labels that is valid when extended by zero, and its activity is $e^{-\beta E_\gamma}$. The extra constraints are genuine source relations. There is no factorization of the two physical fault sectors.

\begin{lemma}[Setwise rarity and all fault prefixes]\label{lem:ls}
At sufficiently large fixed $\beta$, the occupied top syndrome coordinates under \eqref{eq:pi} have an arbitrarily small fixed setwise parameter $r$, meaning $\Pr(B\subset\supp\sigma)\leq r^{|B|}$ for all fixed sets $B$. For any random set $A$ with sufficiently small such parameter, the probability that it contains the support of a valid bottom-reaching syndrome is at most $CNe^{-cN^\theta}$. With a deterministic set $F$ the explicit estimate is \eqref{eq:witnessbound}.
\end{lemma}
\begin{proof}
The number of labelled connected vertex sets of size $n$ through a fixed vertex is at most $C_0^n$, by recording a depth-first walk of length at most $2n$ and labels. Suppose $q$ is chosen so
$\sum_{\gamma\ni v} e^{-\beta E_\gamma}q^{-|\gamma|}\leq1$ uniformly. To bound the probability that every vertex of $A'$ is occupied, pick the first uncovered vertex, enumerate its polymer, delete the vertices it covers from the required set and continue. For any specified compatible cover the probability it is present is at most the product of its activities, by injective deletion. The sum of such products is at most $q^{|A'|}$ by induction. In fact each first polymer costs its activity and reduces the required set by at most $|\gamma|$. The stated sum controls all choices. By \eqref{eq:component-energy}, $q=e^{-\beta c_0/2}$ works for large $\beta$. A set of $j$ specified top bits occupies at least $j/B_0$ distinct vertices for fixed label bound $B_0$, so its parameter is at most $q^{1/B_0}$.

If the terminal reduction is nonzero, some connected component of the history reaches the relevant bottom variable with nonzero syndrome. In isolation this is valid, and its $k$ halving steps require at least $2^k$ top syndrome bits in that sector. Use the history constraint graph without the free spin variables for this count. A component of total top weight $w$ has at most $C_Hw$ vertices. All possible labelled witness components of this weight number at most $CNC_1^w$, by the same walk estimate. Each specifies $w$ particular top bits. Thus the bad probability is at most $CN\sum_{w\geq 2^k}(C_1r)^w$. With a deterministic set $F$ one instead uses $r^{w-|F|}$. The enclosing support need not be a valid syndrome.

Each replacement grows the data count by at most a fixed factor. If $N\leq C B^k$ for a fixed pair growth bound $B>1$, take $\theta=\log 2/\log B$, so $2^k\geq cN^\theta$. With $C_1r<1$ the geometric sum proves the claim. The counting mechanism uses the source history and Peierls arguments in BDL Section 5. The full scopes here yield valid component deletion and allow the modified internal weights and the additional fault envelope.
\end{proof}

In particular every prefix of a sequence of single-site flips has a valid syndrome in the union of the initial syndrome support and the affected check footprints. When this union contains no witness, the one-site cocycle telescopes to a scalar for the entire sequence.
\section{Positive compensation and its finite sampler}\label{sec:compensation}

We give the construction for a finite categorical Pauli law on each complete cell. The Pauli group modulo phases is a finite binary additive group on that cell. Let $u_i=1-\widehat\nu_i(0)$. Its convolution inverse has coefficients $c_i$ with
\[
 \|c_i-\delta_0\|_1\leq\frac{2u_i}{1-2u_i}.
\]
This is the Neumann series in the finite group algebra, using the total absolute coefficient norm. For sufficiently small $u_i$, $c_i(0)>0$ and $\sum_{e\ne0}|c_i(e)/c_i(0)|\leq C u_i$. Applying the representation by label shifts gives a true inverse for $K_i$, even if several Paulis give the same shift.

\subsection{Linked local weights}

For a location $i$ enlarge its footprint from all labels it can shift to all arguments of any energy factor meeting those labels. Put an edge between vertices with intersecting enlarged footprints, and let $D_I$ bound the resulting degree. This is a fixed-degree graph. In particular two shifts that enter the same resonance energy are joined even if their sets of flipped coordinates are disjoint. A connected nonempty cell set $C$ has activity at an input label $x$
\[
 z_C(x)=
 \sum_{e_i\ne 0,\ i\in C}
   \left(\prod_{i\in C}\frac{c_i(e_i)}{c_i(0)}\right)
   \exp\{-\beta[E(x+\sum_{i\in C}g(e_i))-E(x)]\}.
\]
The shift energy change is bounded in absolute value by $E_0|C|$ for fixed $E_0$, since each cell touches boundedly many terms. There is therefore a uniform bound $|z_C(x)|\leq a_0^{|C|}$ with $a_0=C e^{\beta E_0}\max_i u_i$. Expanding the product of the inverses and splitting any selected set of locations into its connected components gives a hard-core partition function $Z_x$ with these signed activities. Disjoint nonadjacent components affect no common energy factor, so the energy exponential factors exactly. Up to a constant independent of $x$ this inverse weight is $\pi(x)Z_x$.

Use the Koteck\'y--Preiss theorem \cite{kp}, in its weighted form \cite[Theorem 2]{mannminko}. For activities $w_\gamma$ of incompatible finite polymers, it requires nonnegative sizes $a(\gamma),d(\gamma)$ with
$\sum_{\gamma'\not\sim\gamma}|w_{\gamma'}|e^{a(\gamma')+d(\gamma')}\leq a(\gamma)$.
It gives a nonzero partition function, an absolutely convergent logarithm and the corresponding weighted absolute cluster bound for clusters incompatible with a prescribed polymer. Here incompatibility includes self-incompatibility. Take $a(C)=d(C)=|C|$. Rooted connected sets at size $n$ are at most $C_I^n$ for a fixed $C_I$. Thus
\[
 A_0:=\sup_i\sum_{C\ni i}a_0^{|C|}e^{2|C|}
 \leq \sum_{n\geq 1}(C_I e^2 a_0)^n.
\]
For $(D_I+1)A_0\leq1$ the hypothesis holds. The same condition applies after restriction to any location subset and when the nonidentity inverse coefficients are scaled continuously from zero to their chosen values. The real partition function starts at one and never vanishes, hence $Z_x>0$. Since $K^{-1}$ preserves total mass, $\mu=K^{-1}\pi$ is a positive normalized law.

Group the logarithm by the distinct union $S$ of the cell sets in a cluster. Every such union is connected. This gives $\Psi=\log Z_x=\sum_S\psi_S(x)$, with
\begin{equation}\label{eq:log-bound}
 \sup_i\sum_{S\ni i} e^{|S|}\|\psi_S\|_\infty\leq A_0 .
\end{equation}
For completeness, mark one occurrence of a polymer $C$ containing $i$ in each cluster meeting $i$. Marking overcounts. The marked series for $z_C\partial_{z_C}\log Z$ equals $z_C Z_{\mathrm{comp}(C)}/Z$. Its ratio is the exponential of minus the log clusters incompatible with $C$. Use the theorem with activities tilted by $e^{|C'|}$. The absolute coefficient norm of this exponential is at most $e^{|C|}$. The remaining factor is bounded by $a_0^{|C|} e^{|C|}$, giving \eqref{eq:log-bound} after summation. The uniform majorants hold before taking the supremum over $x$. This accounts for repeated occurrences of the same polymer.

Let $Z_{x,A}$ be the restricted partition function on a subset $A$ of locations. Then
\begin{equation}\label{eq:mobius}
 \psi_S(x)=\sum_{A\subset S}(-1)^{|S|-|A|}\log Z_{x,A}.
\end{equation}
Indeed a cluster of union $T$ appears in the restricted logarithm precisely when $T\subset A$. Its alternating sum is zero unless $T=S$. Thus the finite evaluation includes clusters of all multiplicities. Truncating to $|S|\leq j$ gives $\Psi_j$ with
$\|\Psi-\Psi_j\|_\infty\leq CNe^{-j}=B_j$, by \eqref{eq:log-bound}. The normalized law proportional to $\pi e^{\Psi_j}$ is bounded by $e^{2B_j}\mu$.

On the history graph, $\psi_S$ reads only the top history variables and the spin variables touched by its enlarged footprints. Write $A_S$ for that set. There are fixed constants such that $|A_S|\leq C|S|$ and each history vertex belongs to the enlarged footprint of only boundedly many individual locations. Therefore
\begin{align}
 b_1&=\sup_v\sum_{S:v\in A_S}2\|\psi_S\|_\infty=O(A_0),\
 b_2&=\sup_v\sum_{S:v\in A_S}4|A_S|\|\psi_S\|_\infty=O(A_0).
\end{align}
The same bounds hold for every truncation. They follow by a union bound over the individual locations touching $v$ and $|S|\leq e^{|S|}$. The rates below use the positive energy and these local variation estimates.

\subsection{Sampling with controlled warmth}

Represent a history by its compatible component list $\Gamma$. Under the normalized law proportional to $\pi e^{\Psi_j}$, the ratio of adding an admissible $\gamma$ to its deletion is
\begin{equation}\label{eq:birth}
 r_\gamma(\Gamma)=
 \exp\{-\beta E_\gamma+\Psi_j(x_{\Gamma+\gamma})-\Psi_j(x_\Gamma)\}
 \leq e^{-\tau|\gamma|},\qquad \tau=\beta c_0-b_1.
\end{equation}
This uses \eqref{eq:component-energy} and the fact that adding $\gamma$ changes only the variables on its support. Deletion of a specified component is injective, so its probability is bounded by $e^{-\tau|\gamma|}$, even with the interactions $\Psi_j$. Let $C_H'$ bound the number of labelled components per root by $(C_H')^n$ at size $n$. For $\tau>\log C_H'$ the probability of any component larger than $l$ is at most $V_0\sum_{n>l}(C_H'e^{-\tau})^n$. Choose $l=O(\log(N+2))$ so this probability is at most $1/2$. Denote by $\mu_j$ the truncated-interaction law further conditioned on having no component larger than $l$. The sampler uses this restricted law. This restriction adds only a factor two to its pointwise upper bound $2e^{2B_j}\mu$. Since the protocol uses a warmth comparison, the discarded mass of the target is not charged as a trace error. The trace error is the accuracy of sampling this new normalized law.

Enumerate all valid labelled components up to size $l$ into a list of size $P_0=\poly(N)$. The empty-list case is trivial. Repeatedly select a component uniformly and an independent fair birth/death bit. In a death step delete it if present. In a birth step add it if admissible and absent with probability $r_\gamma(\Gamma)$. This chain on compatible lists is reversible by \eqref{eq:birth}, and deleting to the empty list connects all states. Use distance given by the sum of the sizes of components in the symmetric difference. Couple a pair of lists differing by just one component $\gamma_0$ with the same trial and uniform random number. The deletion of $\gamma_0$ contributes $-|\gamma_0|/(2P_0)$ to the expected change. Birth of $\gamma_0$ cannot increase the distance. A birth available in only one list requires an incompatibility with $\gamma_0$. The sum of its possible weighted increases, before the factor $1/(2P_0)$, is at most $(D+1)S_1|\gamma_0|$ with
\[
 S_1=\sup_v\sum_{\gamma\ni v}|\gamma|e^{-\tau|\gamma|}
       \leq\sum_{n\geq1}n(C_H'e^{-\tau})^n .
\]
For a common compatible prospective birth $\lambda$, a log interaction can change its rate difference only if its scope hits both $\lambda$ and $\gamma_0$. The mixed difference of that interaction is bounded by $4\|\psi_S\|_\infty$. The mean value theorem for the exponential and the two upper bounds in \eqref{eq:birth} give
\[
 |r_\lambda(\Gamma+\gamma_0)-r_\lambda(\Gamma)|
 \leq e^{-\tau|\lambda|}\!
        \sum_{S:A_S\cap\lambda\ne\varnothing,\ A_S\cap\gamma_0\ne\varnothing}
                4\|\psi_S\|_\infty .
\]
Its summed weighted cost is at most $b_2S_1|\gamma_0|$, by summing first over vertices in $A_S$ and then over vertices in $\gamma_0$. Other transitions do not increase distance. Choose $\beta$ large and then $p$ small, so $\tau>0$ and $(D+1+b_2)S_1\leq1/2$. Contraction of the one-component distances is by a factor at most $1-1/(4P_0)$. The distance is the shortest delete/add path weight, so gluing the couplings along such a path gives this contraction for arbitrary pairs. Compare with a stationary sample and use distance at least one when the lists differ. After $O(P_0\log(2V_0/\delta))$ trials the law is within $\delta$ in total variation. All constants are independent of the size.

To evaluate one trial, enumerate connected cell sets up to size $j$ and use \eqref{eq:mobius}. If a cell has at most $q_I$ Pauli labels, direct expansion of its restricted sums gives $O((1+q_I)^j)$ terms per interaction, up to polynomial factors. The log arguments for a subset $A$ lie between $e^{-A_0|A|}$ and $e^{A_0|A|}$ by \eqref{eq:log-bound}. Arithmetic with $O(\poly(j,\log N)+\log(T/\delta))$ guard bits, where $T$ is the trial count, suffices for additive Bernoulli error $O(\delta/T)$ per trial. Indeed the signed sums have at most exponentially many terms in $j$, each of bounded exponential magnitude in $j$, and lower bounds as above. The alternating sum adds at most $2^j$ terms. Subsequent sums and the bounded birth probabilities preserve inverse-polynomial precision losses at these truncation lengths. Uniform list selection and acceptance may be performed with a finite random-bit cap and charged in the same error. Thus $j,l=O(\log N)$ and $\log(1/\delta)=\poly(N)$ give a polynomial-time sampler. All rates are probabilities derived from positive weights. The signed expansion is used only to compute the weights.
\section{Protected compilation and the terminal instruments}\label{sec:active}

This appendix specifies how the finite-speed active circuits realize the comparison in the main text. For each integer $j\geq0$, let $W_j$ be the concatenated Steane code isometry and $\mathfrak d_j$ the recursive ideal decoder with its syndrome register retained. Level zero is a single carrier. At a fixed syndrome, $\mathfrak d_j$ is a Pauli correction followed by virtual unencoding. Every Pauli applied to $W_j$ therefore has a definite syndrome and a logical Pauli. Choose the corresponding syndrome-only representatives once and use this decoder throughout.

\subsection{A fixed-clock local fault-tolerant library}

The base library uses the Steane code with the classical Hamming code $C$ and its dual $C^\perp\subset C$. Its logical operations are CSS preparation, Clifford gates $H$, CNOT and Pauli, idle, and destructive $X$ and $Z$ measurement. This suffices for CSS bank encoding and for all recovery and feedforward. For example an encoder can make the uniform superposition over the $X$-stabilizer word space using Hadamards and binary linear CNOT operations. A controlled addition of the fixed logical-$X$ word places the unknown input in the two disjoint logical cosets, implementing the isometry without measuring it. The desired word $D_\sigma$ can then be applied by padded Pauli slots.

We use the distance-three extended-rectangle (exRec) criteria of Aliferis, Gottesman and Preskill \cite[Sections 2--4, 7--8]{agp}. Their good-rectangle reduction uses an error correction (EC) before and after each gate, the trailing EC shared with the next rectangle. The distance-three conditions are that a fault-free EC clears an arbitrary syndrome and corrects a single error, one fault in EC leaves a gauge with a single-error representative, a fault-free gate does not increase the number of errors beyond the allowed input count per output block, and one fault on clean input adds at most one error per output block. Correctness compares logical action after the actual leading EC. Their truncation rule charges overlapping final corrections to the rectangles that retain them. With a fixed finite template and the joint primitive support bound of \cref{sec:faultmodel}, the probability of a bad retained level-$j$ rectangle obeys
\begin{equation}\label{eq:threshold}
 p_j\leq C_0(C_1p)^{2^j}
\end{equation}
for sufficiently small $p$. Indeed the truncation rule supplies a witness with $2^j$ distinct primitive faults by choosing two disjoint bad children at each parent. The number of choices is bounded by a fixed constant to the power $2^j$, and each prescribed set has probability at most $p^{2^j}$. This uses the joint support bound, irrespective of the Pauli-label correlations. The next paragraphs describe the fixed schedule and the preservation of the local hypotheses. No numerical threshold from a nongeometric circuit is used.

Use verified ancillas with two fixed padded slots. Independently prepare a candidate and its verifier in each slot. A fault-free slot accepts deterministically. Choose the first report of acceptance, or use the first slot if both reject. With one fault at least one slot is clean. If a faulted candidate is accepted it has at most one error modulo stabilizers of the known stock. The whole stock is consistently selected before it couples to data. Seven padded same-index rail exchanges realize selection, with the same support schedule on both branches. A single fault in the exchanges affects at most one retained share. The rejected stock and its verifier are discarded. This is a fixed-time implementation of the verified-stock principle.

Here are the finite checks for this particular seven-share version. Index the Hamming columns by the nonzero vectors of $\F_2^3$ and let the basis of $C^\perp$ be systematic on the first independent triple of columns. To prepare $\ket{0_L}$ use $H$ on the three pivots and CNOTs to their nonpivot row entries. Verify with transversal CNOT into the second $\ket{0_L}$ and require the destructive word to be in $C^\perp$. A transversal $H$ supplies $\ket{+_L}$. For $X$ EC use this latter stock as target of the data CNOTs and measure $Z$. For $Z$ EC use a fresh verified $\ket{0_L}$ as control and measure $X$. Each correction applies the standard Hamming representative of the reported syndrome, separately in each sector. In the ideal branch the verifier word lies in $C^\perp$ and the EC word has zero Hamming syndrome. The actual sign offsets therefore determine the selection and correction independently of ideal random measurement bits. The EC records do not measure the logical state.

The accompanying exact Pauli check is a finite proof by enumeration. Its state is the $X,Z$ bitmask on each live share. Reset clears both bits of that share, $H$ swaps them, CNOT adds the control $X$ to target $X$ and target $Z$ to control $Z$, and a $Z$ measurement reports the $X$ offset. Enumerate all $3$ or $15$ nonidentity Pauli labels after every one- or two-wire location, respectively. Check the verified stock modulo $X(C^\perp)$ and $Z(C)$, and EC on code inputs modulo $X(C^\perp)$ and $Z(C^\perp)$. A correction pulse fault can be moved to its following idle. An exchange fault can be moved to an idle on the retained share immediately after selection. There are $912$ one-fault stock cases, $2160$ clean-input EC cases and $138240$ one-fault EC cases on one representative of each of the $64$ incoming gauge values. All satisfy the required output error bound. Other fixed-gauge input errors differ by a normalizer, and syndrome extraction is invariant under logical Paulis. The zero-fault EC is checked on all $128^2$ Pauli masks and reduces to its two Hamming corrections. The destructive $Z$ measurement corrects all one-coordinate errors of a Hamming word, since different single columns give different nonzero Hamming syndromes. Applying $H$ gives the $X$ measurement. The verifier and correction tests are evaluated on the masks with the exact code identities above, which makes them exhaustive for the quantum circuit on arbitrary logical states, including a reference.

For a CNOT rectangle with one fault, either the leading ECs both clean the gauges, or one leading EC can leave one residual error while the other is clean. A fault on the transversal CNOT then affects at most one share of each block in the former case. In the latter case the clean CNOT spreads one error to at most one share of each block. A clean trailing EC removes those errors. A faulty trailing EC sees clean inputs, so after ideal decoding its remaining error is removed. The same argument covers $H$, Pauli and idle, with $H$ exchanging the CSS types. Preparations use the same known-stock tests. This proves the channel form of correctness by the syndrome-block reasoning in \cite[Definition II.5]{cmh}: compare with the same leading EC, and allow the operation on its gauge to depend on the fault path. A gauge is not assumed initially clean on an arbitrary block.

\subsection{Local moves, recursion and mixed levels}

The fixed logical template above can be built using short gates. Place each named child wire in a tile with private EC work space, and reserve a connected mesh of blank child tiles. Bring operands to adjacent positions along the mesh, run the intended child gate, then return them. Move only live to blank, and remove or replace the old scratch before it is used again. This is the blank-routing method of \cite{gottesman}. For example, use home anchors on a pitch-four grid, disjoint corridors along coordinate planes of residue zero, and a separate entry from each home. Store the first operand in a parked tile off the mesh while moving the second. All paths for this fixed template have bounded length at the child scale. Add idles for every live wire and deliver the trusted classical signals on the same padded clock.

In a move into blank, a fault can alter the live output and the discarded output. Only the first is retained. In a fixed primitive fault path, commute its Pauli along the unique live wire to its next intended location. Conjugation by the next Clifford leaves it in the allowed support of that operation, a measurement gives a permitted report fault, and a reset discards it. If the wire ends with an output, include its output idle as a location. No added physical location has two live targets except an intended gate. The number of routed preimages per original child location is fixed. Distinct original fault support requirements have disjoint physical preimages. Selection and correction choose whole stocks and Pauli labels while the padded schedules remain fixed. The ownership of shared EC is unchanged by routing, since a routed location inside such an EC is owned by that same EC. Thus the one-fault proof and the disjoint-witness count of \cite[Sections 3--4]{agp} apply with a larger constant. A level-$j$ wire move across two adjacent tiles moves its seven child shares one at a time, with leading and trailing EC. Each bad child can affect only one live child share. A physical tile of side $A^j$ and a duration at most $B^j$ suffice for local level-$j$ templates, for fixed integers $A,B$. They include private scratch and finite-speed signal delays. This establishes \eqref{eq:threshold} for the augmented library by the recursion that each bad retained parent rectangle has two disjoint bad children, chosen among a fixed number of child locations.

For conversion between adjacent levels use the Steane teleportation interfaces of \cite[Appendix A.3 and Lemma III.7]{cmh}. The elementary circuit consumes a hybrid Bell pair, with one end a single child and the other encoded in seven children, measures the incoming state and its matching half in the Bell instrument and corrects the untouched half. Preparation is by a CSS encoder and a CNOT to the known second half. Child Clifford, correction and measurement circuits are localized by the rule just described. For a fixed Pauli path, Lemma III.7 says that if the retained lower-level rectangles are well-behaved and the elementary interface at their reduced level is fault free, the virtual decoder of the converted state equals the virtual decoder after the \emph{same} leading EC, with a channel on its gauge. It holds for both directions. Its proof uses the circuit transformation of Lemma II.6, which requires each retained gadget identity in the compound circuit. The support pullback and one-fault checks above supply those identities. The elementary conversion work is constant in child locations, so its exception is $O(p_{j-1})$, rather than $O(p_j)$, at the $j$ to $j-1$ boundary. The definition keeps the actual leading EC whenever the source identity does. Preparations, movements and subsequent EC at a new level enter the compound circuit; incoming gauges are not assumed noiseless.

\subsection{Landing on the hierarchical geometry}

The BDL placement gives more than bounded unit density. Let $\lambda$ be its fixed spatial scaling and $\ell$ its fixed subdivision, of order $\lambda$. Each old face has at most $C\ell^2$ fine descendants, including the bounded number from the thickened boundary. Fix a deterministic parent assignment at a shared boundary. Descendants through $h$ levels lie within $O(\lambda^h)$ of the scaled parent face, by summing the displacement at each perturbation and interpolation. A final ball of radius $\lambda^h$ can intersect descendants of only $O(1)$ faces in the corresponding inverse-scaled ball, by the original uniform face density. Each vertex belongs to a face. Thus the data count in a physical ball of radius $r$ is at most $C'(1+r)^d$, where $d=\log_\lambda(C\ell^2)<3$ upon taking $\lambda$ sufficiently large. The constants in the face count do not grow with $\lambda$, since the replacement is a fixed number of planar subdivisions and boundary strips. The recursive coordinate displacement also bounds the diameter by $O(\lambda^{2k})=\poly(N)$.

Take a fixed power $R_0$ of the tile scale $A$ with $R_0^{3-d}>A^3$ and enough fixed slack to absorb the density constants. In each nested cube of side $R_0^j$, assign a level-$j$ block to every final site in that cube. There are $O(R_0^{dj})$ such sites and $\Theta((R_0/A)^{3j})$ eligible slots, so a direct local enumeration assigns them. Here $A$ can be a multiple of six. At the child grid for a parent cube, park each lowered source at indices $x\equiv y\equiv1\pmod3$ and even $z$, using a fixed child location in its tile. Targets have the same $x,y$ residues and odd $z$. The corridor $x\equiv0$ or $y\equiv0\pmod3$ is connected, and every parked tile reaches it in one step. An example route goes to the neighboring $x$ corridor, then to a $y=0$ lane, then through the common $(0,0)$ column, and reverses this sequence to enter the target. All paths stay inside the parent cube after reserving a fixed boundary margin. Route one token at a time in each parent cube and run disjoint cubes in parallel with padded deadlines. Reserve protected idle slots for all other tokens. At the last level the cubes have fixed side length, with finitely many targets each. A fixed further dilation of passive sites leaves a constant-size square grid mesh with a private entry to each of these sites. The same live-to-blank procedure moves them to their exact data positions. Their last bare waits are bounded. Capture uses the reverse routes.

A level-$j$ stage has at most $B_1^j$ operations or idle locations per token for a fixed $B_1$, after raising it to absorb template latency. For example, there are at most $C R_0^{dj}$ occupied slots and each route has length $O(R_0^j/A^{j-1})$. With $K=O(\log N)$ all active geometry, timing and counts are polynomial. Top operations between distant tokens, including the global Clifford circuits, can be serialized on a blank level-$K$ mesh in a larger polynomial cube. The waiting blocks run their own protected idle operations. The same padding and routing fit the known Bell resources at staging. The choice of $K$ in \cref{sec:reader} makes the top number of slots polynomial and its failure exponentially small in $N^\theta$.

Tokens do not touch other live tokens after their Bell splice except in the final disjoint bounded-cell rotation layer. A scratch site that was used by a token can be used by another only after independent replacement. Hence distinct tokens have disjoint primitive location domains. A corresponding statement holds in reverse local capture before global protected read, with the read leading EC assigned to its token. These domains are independent in the calibrated product model. For the general fault model their faults can be correlated. Per token, declaring every necessary same-level and adjacent-level rectangle good has complement bounded by
\begin{equation}\label{eq:local-budget}
 C_2 p+C_3\sum_{j\geq1} B_1^j p_{j-1}=O(p).
\end{equation}
Use $p_0=p$ for the primitive level and \eqref{eq:threshold} at higher levels. The rapid decrease in $j$ makes the sum bounded by a constant times $p$ for all sufficiently small $p$. Top waiting circuits with polynomial work are also covered since $K$ is a fixed positive multiple of $\log N$ in this construction, or they can be charged to the top exception. The finite bare stage costs the first term. Success of the local path is used to bound its Pauli mass, never to condition its law.

\subsection{The physical Bell splice and its independent noise}

An ordinary fault-tolerant encoder can leave correlated physical gauges across its correct logical blocks. Applying private lowering circuits to these blocks would not itself yield independent terminal errors. Use a separate encoded Bell resource on $(B_i,C_i)$ for each destination, with $C_i$ never acting as an operand of the global writer or Bell measurement. If the primitive path of this resource gives a physical Pauli translate $(E_B\otimes E_C)(W_K\otimes W_K)\ket{\Phi}$, decompose
\[
 E_B W_K=R(a)W_K\ell_B,qquad
 \mathfrak d_K R(a)W_K\ket\psi=\ket\psi\otimes\ket a .
\]
The resource's actual leading EC on $B_i$ is included before this decomposition. The Pauli $R(a)$ is the syndrome-only representative for the same decoder used by the Bell instrument. Moving $\ell_B$ across the Bell state shows that the resource is also
\[
 (R(a)\otimes \widetilde E_C)(W_K\otimes W_K)\ket\Phi,
 \qquad \widetilde E_C=E_C\overline{\ell_B^{\mathsf T}},
\]
up to phase, where overlining denotes a physical logical Pauli. The entire right-hand labelling depends on the resource-local path. This convention avoids choosing two inconsistent virtual gauges.

Perform the protected Bell measurement on the incoming block and $B_i$, using the protected CNOT and destructive $X,Z$ reports. The incoming block's actual leading EC is part of the protected global computation. Consider the good compound fault patterns from preparation through this destructive instrument, including the intervening idles. By the measurement case of \cite[Definition II.5 and Lemma II.6]{cmh}, the decoded Bell outcome is the outcome of the ideal logical instrument on the actual inputs after their leading EC. That identity is an equality of quantum instruments after the indicated decoders. Tensoring it with the identity on $C_i$ and on the client reference retains their states on every decoded outcome. The measured-half gauge is discarded. In particular it is insufficient to show that reported Bell bits have the correct marginal law.

For the canonical resource above, the logical teleportation Kraus operator on a given Bell report is one half of the corresponding logical Pauli, followed by $\widetilde E_C W_K$. Correcting the report with a physical logical Pauli leaves exactly $\widetilde E_C W_K$ on the input. This follows from
$(P\otimes I)\ket\Phi=(I\otimes P^{\mathsf T})\ket\Phi$ and the commutation of Pauli corrections with $\widetilde E_C$ up to phase. The normalized action is the same for all intrinsic Bell reports. The formula is an operator formula, so it also holds on several entangled inputs and an arbitrary reference. Pad the Pauli correction to the same primitive supports and noise laws for all byproducts. Any noise on $C_i$ during the wait and correction is a private record.

The comparison replaces the compound high-level logical computation and Bell classification by the stated ideal logical instruments on the original primitive probability space. It uses the same local resource paths, including on the high-level bad event. On the good patterns, the two comparisons give the same physical conditional output on the $C_i$ and the reference. The difference costs at most the probability of a bad compound pattern in half diamond norm. The number of retained level-$K$ rectangles is polynomial, so this is $\delta_{\rm WR}\leq\poly(N)p_K$, with the actual leading-EC conventions above. The comparison makes no assertion about the distribution of surviving marks conditional on the global good pattern.

On every fixed local lowering path, including its own bad paths, the logical action at a given syndrome has a Pauli description. To justify this, propagate Pauli offsets through the fixed Clifford gates and stabilizer meters. A logically blind syndrome measurement changes the measured report by the commutation sign and leaves its data in a definite gauge. A known-state verification only selects one whole Pauli translate of the prescribed resource. An elementary hybrid teleportation measures the logical qubit in a Bell pair and applies a Pauli from the reports. For Pauli-translated resources and input codes, every true physical Bell bra on the measured shares restricts either to zero or to a scalar times a logical Bell bra. For instance, if both halves use an isometry $W$ and the physical Bell word is indexed by $P_b$, the contraction on the input is proportional to $W^*E_B^{\mathsf T}P_b E_A W$. It is zero unless the Pauli normalizes the stabilizer, and otherwise is a logical Pauli up to phase. A report error changes the applied Pauli, and intrinsic outcome bits are input independent. This proves the assertion through all the local lowering and raising steps. Uncomputing a local gauge before discarding scratch also has this property. No other outcome-dependent operation on an unknown state is used.

The resulting error of a lowering route is a Pauli on its one final physical token. Its law is input independent, and it is identity on the all-good local event by the same level-change identities. A nonidentity endpoint on token $i$ therefore has a witness entirely in that token's private domain $P_i$. Include its resource and local measured-half leading EC, its private waits, lowering and otherwise bare operations. For any prescribed collection of tokens $T$, select a witness for each. The primitive sets in such a selection are disjoint. The joint support hypothesis and a union bound give
\begin{equation}\label{eq:endpoint-LS}
 \Pr(T\subset\supp E_{\rm end})
 \le \sum_{\{W_i\subset P_i:i\in T\}} p^{|\bigcup_{i\in T} W_i|}
 =\prod_{i\in T}\Bigl(\sum_{W_i}p^{|W_i|}\Bigr)
 \le (Cp)^{|T|}.
\end{equation}
The last witness-weight sum is precisely bounded by the count in \eqref{eq:local-budget}, using the same exRec witness constants at each level, not just a marginal union bound. Some private leading locations are also part of a top comparison. This requires no additional independence because \eqref{eq:endpoint-LS} only uses disjointness between different private domains and is unconditional.

When primitive paths are independent, the quantum Pauli marks are independent across landing tokens. In the compensated writer a bath label is written by a padded flip of a fresh diagonal reset and contributes a private Pauli mark. Grouping the records within their bounded matched supports and commuting the final full-cell depolarizer before $U_i$ gives \eqref{eq:terminal-product}. In the general model the zero-syndrome writer leaves the stock spins alone and retains the support law \eqref{eq:endpoint-LS}. Its marked rotation faults can be moved into the diagonal input coordinates by cellwise conjugation. No state-dependent acceptance is used after consuming the unknown input.

\subsection{Protected capture and final decoding}

The inverse circuit begins after the inner attenuation. The initial physical data can be arbitrary, including correlations with the spins, exterior and reference. The local rotation $U^*$ and its declared marked faults are followed by the private route and actual upward interfaces. By the same fixed-path Pauli argument, their outputs are Pauli translates of the encoded input qubits. At the entrance to the global read circuit, include its actual local leading EC on each token in that token's capture record. Define the capture Pauli using $\mathfrak d_K$ at this boundary. This pays any logical effect of that noisy EC and does not postulate a correctable arbitrary gauge. The read private witnesses give \eqref{eq:endpoint-LS} by the same disjoint-domain argument. Combining them with the declared supported inverse-rotation faults gives the $Y_R$ operation. With covariant independent cell noise this specializes to the product read-cell Pauli law $\nu^R$. Its labels are drawn independently of the released quantum state.

Now use the protected Clifford circuit for measuring all source checks on the $N$ captured logical qubits. The checks can be extracted with ancillas on the level-$K$ tokens. Each intended Pauli recovery is a fixed-support padded gate, and the classical computation of $D_\sigma$ is polynomial by Appendix~\ref{sec:history}. Set a total padded recovery rule if reports are inconsistent. Good logical measurement paths yield the true valid syndrome and the wrong-report paths are charged to the top exception. The well-behaved circuit identity \cite[Lemma II.6]{cmh} uses the exact same actual local leading EC as the capture comparison, and intertwines the subsequent measurement and recovery with the ideal logical circuit on those captured Pauli-shifted inputs. The probability of a fault pattern where this comparison fails is $\delta_{\rm RD}\leq\poly(N)p_K$. The output of the physical inverse bank encoding is a level-$K$ Steane block. Good output rectangles leave an ordinary correctable gauge in the concatenated sense. Evaluating the output by $\mathcal D_K$ does not prescribe an ideal final physical unencoding step.

\subsection{Calibration for the compensated instrument}

The stochastic hardware contract supplies repeatable primitive location tables, or tables with a uniform bound on likelihood drift. The endpoint Pauli probabilities can be obtained offline by simulating the finite Pauli-path circuit of a cell, including the actual stock verification, reset, route and full-cell last noise. All operations in this simulation use binary Pauli propagation, stabilizer-state updates and trusted classical commands on polynomially many slots. The non-Clifford rotations contribute their exactly factored full-cell marks. No tomography on the client's input is used.

For an explicit accuracy budget let $P_N$ bound the primitive count per cell. Supplied primitive probability tables to additive precision $O(\kappa/P_N)$ suffice, with a constant depending on the endpoint floor, by a product coupling of the simulated primitive choices. The error in any endpoint category is at most the sum of their primitive errors. Tables may be known from the specified model, or measured off-line by qualified local assays of the finite supported instruments with bounded response contrasts. In the latter case, for bounded outcomes the usual independent-sample concentration estimate costs $O((P_N/\kappa)^2\log(P_{\rm all}/\delta_{\rm cal}))$ assay trials per table, where $P_{\rm all}$ bounds the total number of tabulated slots. This calculation presumes calibrated bounded-support assays, or supplied tables and their drift bound. The theorem does not infer an actual microscopic fault model by fitting single-site marginals. Repeating the cell simulations to estimate their joint categorical probabilities to additive $O(\kappa)$ costs the repetitions stated in \cref{sec:reader}. Normalize the resulting tables with the true positive floor reduced by a fixed factor. Additive precision at that floor gives \eqref{eq:calibration}. Any difference between the qualified tables and subsequent controls is within the stated drift budget. Tensor independence is a property of the schedules and reset supplies, not of this parameter estimator.
\section{Preparation of the finite XY reservoir}\label{sec:cooling}

This is a separately powered preparation option for \eqref{eq:xy}. It uses a positive-temperature energy-resolving Davies preparation port at the physical endpoint $\sigma_1^x$. The stated generator is the physical access model during preparation. The weak-coupling derivation of Davies generators \cite{davies} is not being applied to justify an approximation over the passive interval.

Use the exact modes $a_k$ of the chain. The decomposition of the endpoint coupling into Bohr components has annihilation component $u_{1k}a_k$ at the frequency $\varepsilon_k$ and the adjoint at its opposite frequency. This is a direct consequence of $[H_E,a_k]=-\varepsilon_k a_k$ and $c_1=\sum_k u_{1k}a_k$. All $\varepsilon_k$ are distinct for $w\ne0$. A spectrally resolved port calibrated to the actual frequencies has dissipators with jumps $a_k^*,a_k$ at rates $\gamma_k p_k,\gamma_k(1-p_k)$ respectively, where $p_k$ is as in \cref{sec:scope}. The native $H_E$ also acts during preparation. Assume the spectral supply has a two-sided thermal ratio at each frequency and a total strength at least $c\Gamma_L$ in the fixed band before multiplication by $|u_{1k}|^2$. Then
\begin{equation}\label{eq:rate}
 \gamma_{\min}=\min_k\gamma_k\geq c'\Gamma_L(L+1)^{-3}.
\end{equation}
Here $|u_{1k}|^2\geq 8/(L+1)^3$ follows from the sine bound at the closest mode to the band edge. Relative uncertainties in total rates preserving the ratio and the lower bound do not change the target. If only the upward-to-downward ratios change, keeping the resolved jump operators and the minimum total rate, the stationary occupations become $p_k'$. In that case add $\sum_k |p_k'-p_k|$ to the error for the stated target, by coupling the two product mode laws. This estimate does not cover errors in the actual spectral selection.

\begin{proposition}[Finite warm stock preparation]
Let $\mathcal P_T$ be the preparation channel at time $T$, and let $\mathcal T_{\Sigma_E}$ replace the chain by its actual canonical state, tracing out its old contents. Under the port just specified,
\[
 d_\diamond(\mathcal P_T,\mathcal T_{\Sigma_E})
 \leq L e^{-\gamma_{\min}T}+\tfrac12\,4^L e^{-\gamma_{\min}T/2}.
\]
In particular $T=O(\Gamma_L^{-1}(L+1)^3[L+\log(1/\delta_E)+\log(L+1)])$ suffices for the error $\delta_E$ in \eqref{eq:complete}.
\end{proposition}

\begin{proof}
Use the canonical fermionic occupation basis $\ket x$, $x\in\{0,1\}^L$. The diagonal entries evolve by independent two-state birth and death chains for each mode, at the rates given above. Each has stationary occupation $p_k$ and a coupling to it that fails with probability at most $e^{-\gamma_k T}$. Thus the joint diagonal has total variation error at most $\sum_k e^{-\gamma_k T}$ uniformly over initial configurations. For an initial correlated state with a reference, diagonal entries are positive reference operators with total trace one. Mixing each of their coefficients improves the joint diagonal part by the same half trace bound. The replacement channel keeps exactly the sum of these reference operators as its marginal.

For off-diagonal matrix units $\ket x\bra y$, the set $D(x,y)=\{k:x_k\ne y_k\}$ is preserved by all recycling terms. For a differing mode there is no recycling term and the two damping operators contribute exactly $-\gamma_k/2$ times the coefficient. For a mode on which $x,y$ agree, the jumps transport the two occupations together, at the magnitude of the ordinary outgoing rate. The fermionic ordering signs have modulus one and the Hamiltonian contributes a phase. For reference-valued coefficients use the sum of their trace norms in each fixed differing-set block. The infinitesimal change due to transport is nonpositive by the triangle inequality, since its absolute incoming rates cancel corresponding diagonal outflow. Equivalently each infinitesimal transition has induced column norm at most one after removing the differing-mode damping. Hence that sum contracts by $e^{-\gamma_{\min}T/2}$ for a nonempty differing set. Each initial block entry has trace norm at most one, as a compression of a joint state by norm-one maps. At most $4^L$ entries contribute, and summing their norms bounds the trace norm of the off-diagonal part. The estimate is uniform in the dimension of the reference.
\end{proof}

The minimum adjacent mode spacing, from the cosine difference, is of order $|w|/L^2$. Resolving the frequencies therefore costs a real size-dependent spectral resource. The stipulated preparation may use an inverse-polynomially weak $\Gamma_L$ consistent with the declared resolution. For a finite chain of polynomial length and $\log(1/\delta_E)=O(N^\theta)$ the exposure bound is polynomial. If several chains are used, apply the channel estimate with individual errors summing to $\delta_E$, and charge the total chain length and all preparation-port times, or their maximum with parallel ports. The proof charges the $L$ spins, the resolved port, the required rate band and the exposure time. The cold logical interface in \cref{thm:main} does not use this port. It is a resource for the specified canonical experiment. It leaves the refrigeration work and the accuracy of a microscopic implementation of that exact generator as separate physical resources. After preparation, removing the port gives the true $H_E$ alone. Its canonical state is stationary up to the charged preparation error until attachment, when the evolution becomes the exact joint unitary of the main theorem.
\section{A finite noisy crossover at nonzero exchange}\label{sec:crossover}

The main theorems use an inactive inner Hamiltonian during Clifford operations and rotations. We give one additional powered boundary window in the same matched bank. It implements a phase-controlled exchange handover even with a small fixed rate of faults through that whole finite window. The exact phase loop and the complete-cell covariant fault model come from the companion handover notes \cite{phaseloop,crossnoise}. The composition below uses the support estimate of this paper.

\begin{proposition}[Matched-cell boundary window]\label{prop:crossover}
Let the nonzero matched exchange strengths be a common fixed $g>0$. Supply one controllable two-level tag per full matched cell, preserved in its $Z$ coordinate by the ideal window, and qualified exchange quadratures on the disjoint full cells. After the writer's physical $U$ layer, the inner restoration in \eqref{eq:channel} may be implemented by a finite ramp into tagged exchange followed by a smooth handover at fixed nonzero exchange modulus $g$. The end Hamiltonian is the genuine untagged $\Hi$, and the tags are discarded. Use the reverse sequence between detachment and the reader's $U^*$ layer. Both logical channel bounds retain their forms with modified fixed fault and contact constants if
\begin{enumerate}
\item for the zero-syndrome guarantee, faults throughout these windows have exogenous local-stochastic marked full-cell supports, with a trace-preserving supported channel or supported fault trajectory conditional on the record;
\item for the compensated guarantee, the write window uses independent, low-rate complete-cell depolarizing noise on the cell and tag, and the entire resulting Pauli kernel is included in the writer calibration. The read window has independent small-parameter marked support.
\end{enumerate}
The extra control time is $O(1/g)$ and there are $O(N)$ tags and local actuators. The exchange floor concerns the handover between the tagged and untagged endpoints. The scalar entry and exit ramps and the earlier and later Clifford and rotation windows retain their separately qualified switching.
\end{proposition}

\begin{proof}
On each actual active resonance pair use $X=T_i+T_i^*$ and $Y=\ii(T_i-T_i^*)$, regarded as zero on its inactive complement. Both commute with $Q$. In tag sector $q=\pm1$ use
\[
 h_q(v)=g\,[\cos\phi_q(v)X+\sin\phi_q(v)Y] .
\]
The control starts at $qgX$ and ends at $gX$. For $q=+1$ take the constant axis and duration $\tau=10\pi/g$, for a net identity of its resonant evolution. For the other sector, begin with the piecewise constant axes
\[
 -X,\quad Y,\quad X,\quad Y,\quad -X,\quad X,\quad -X,\quad X .
\]
Take the durations of the first, second, fourth and last plateaus to be variables $T_1,T_2,T_3,T_4$, initially $2\pi/g$. Give the third and fifth durations $\pi/(4g)$ and the sixth and seventh durations $3\pi/(4g)$. At these nominal choices all four variable segments are identities and each opposing pair cancels. The total duration is $\tau$. Replace each jump by a fixed smooth phase curve of duration $\delta$ between its axes, with zero derivatives at both ends. The ramp propagators are analytic in the duration parameter at $\delta=0$ by the rescaled Dyson series. At the nominal solution the four derivatives of the endpoint in local $\mathrm{SU}(2)$ coordinates are, up to the common generator convention, proportional to $-X,Y,\pm Z,X$. The third is conjugated by the fixed quarter turn. Together with the duration derivatives, all equal to one, the four columns are independent. The $Y,Z$ rows force the middle coefficients to vanish and the $X$ row and duration row separate the first and last columns. The implicit function theorem gives positive plateau durations, for sufficiently small fixed $\delta>0$, whose actual endpoint is $I$ at the same $\tau$. This is an exact fixed-size control solve. The finite slew and the amplitudes are fixed hardware specifications, not a limit of zero pulse duration.

Before the write handover use a smooth scalar ramp into $Q+\sum_i g Z_{{\rm tag},i}X_i$, with integral $2\pi/g$, for instance the cubic ramp in \cref{sec:physical} of duration $4\pi/g$. Its exchange factors complete one period. The closed loop then changes the Hamiltonian to $\Hi$ while its total ideal propagator, with the ramp, is $\e^{-\ii\eta Q}$ for the appropriate fixed $\eta$. At that point both the couplings to tags and the noise actuators are removed. For the reverse control, traverse the phase path in reverse. On an active pair every transverse Hamiltonian changes sign under the diagonal Pauli of that pair. Thus the reversed propagator with unchanged signs is conjugate to the inverse propagator and is again identity. The inactive levels are unaffected by both loops. Reversing the scalar ramp restores the inactive gate mode. The bare $Q$ factors commute with $U$ and are diagonal logical-trivial factors in the source coordinates throughout. The reverse window uses the untagged $\Hi$ at its entry, so an independent tag can be introduced there.

To account for actual noise, let $G(v)$ be the product of the ideal resonant and tag propagators. The ideal evolution inside a window is $\e^{-\ii\eta(v)Q}G(v)$, where $G(v)$ is a product over disjoint full cells. In its interaction picture any fault on a marked cell first enlarges at most to that cell and the supports of commuting $Q$ terms meeting it, and then to the complete matched cells meeting that enlargement. This follows by the commuting factorization used in \cref{lem:confinement}. Conjugation by the local $U$ when changing to source coordinates only adds complete cells that meet the support. For all positions of faults in the window, the relevant supports are therefore contained in a single deterministic bounded enlargement of each marked cell. Products, coherent sums or time-ordered channels from these faults stay in the union. For continuous bounded generators the corresponding assertion follows by approximating the evolution with time-ordered products on the same support. The enlargement has bounded incidence, so its random footprint has a small setwise parameter. The known ideal $Q$ phase acts trivially on the logical subsystem at every syndrome. The proof of \cref{lem:coherent} therefore includes these phases and the enlarged marked supports in addition to the original ramp and terminal factors. This uses no dephasing of the held state or the reference.

For compensation at the write, the complete-cell laboratory depolarizers commute with $G(v)$ and with the physical $U$ on those cells. Moving to the rotating frame of $G(v)$ removes the exchange during the whole window, without changing those physical depolarizers. Commuting $U$ to the outside of this evolution then leaves the diagonal-frame $Q$ evolution and an independent marked-cell depolarization circuit. A depolarizing event is an exact mixture of full-cell Pauli conjugations, including the tag. On each nominal Pauli path from a sampled write label, the joint retained data, occupation labels and reference are supported in a single syndrome and occupation sector at every step. Thus the $Q$ phase does not change the density operator on that sector. This justifies an additive label law with the actual window noise included. At fixed window duration a rate-$\lambda$ depolarizing clock has nonidentity mass at most $1-e^{-\lambda\tau'}=O(\lambda\tau')$, where $\tau'$ includes the scalar ramp. Tracing out tags keeps the induced full Pauli distribution on each bank cell. This law is product over cells, can be combined with the original independent endpoint law, retains its positive floor and small mass, and supplies the kernel in Appendix~\ref{sec:compensation}. Its calibration is charged there. For the compensated read we use the support proof with the $Q$ phase retained, since the post-hold state can be coherent. The endpoint exception and witness estimates now give the two claims.
\end{proof}

The real-quadrature-only restriction has a simple obstruction. In the negative tag sector a continuous real coefficient must go from $-g$ to $g$. It has a zero even if diagonal fields are available. The two exchange quadratures remove that obstruction on this finite window. A common calibration error driving every cell is outside the rare-mark estimate. Overlapping active cells need independently qualified dressed controls and noise transport. The proposition leaves unconditional native-on operation through the full encoded Clifford circuit open in this exact reservoir model.
\par
\begingroup
\raggedright

\endgroup
\end{document}